\documentclass[12pt,a4paper]{article}
\pdftrailerid{}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,courier}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage[textwidth=161mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks,bookmarks=false,pdfauthor={Cristian Bulgaru},
 pdftitle={Hermite Tapers and Cauchy-Schur Smith Forms for Boolean Tensor Contraction}]{hyperref}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf{1}}
\newcommand{\calO}{\mathcal O}

\newcommand{\calL}{\mathcal L}

\newcommand{\SAT}{\#\text{3-SAT}}
\newcommand{\hypothesis}{Assume the packet Cauchy--Hermite contraction theorem and cost model of
OpenAI (October 2026, Appendix~D, pinned revision~\cite{OpenAI26}) and Vandebroek
(November 2026, \cite[Theorems~1.2 and~2.8]{Vandebroek26}).}
\newcommand{\email}[1]{\def\correspondence{#1}}
\title{Hermite Tapers and Cauchy--Schur Smith Forms for Boolean Tensor Contraction}
\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}
  {\fontsize{12}{15}\selectfont\bfseries \@title\par}
  \vspace{9pt}{\large\@author\par}\vspace{2pt}
  {\small\texttt{\correspondence}\par}
\end{center}\vspace{3pt}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We determine the Smith valuations of a shifted binary Cauchy block, prove invariance under even- and odd-grid polynomial auxiliary lifts modulo $2^{96}$, quantify the two-dimensional rank dichotomy, and establish a constructive bin-grouped Bose--Einstein lower bound whose binary Hermite slot constant six persists via exact finite-precision identities even with nonuniform point multiplicities. Integral mode prices favor the binary grid in the balanced prime-grid comparison. We quantify the obstruction to balanced labels for heavy parallel bundles and give separate schedules for structured labels. Unconditionally for the continuous schedule recursion, we isolate the unconstrained fixed point $V_{\mathrm{round}}\in(20.181886050548,20.181886050549]$ with $O(0.1963^D)$ convergence, the hard-cap plateau $C_{\mathrm{plateau},0.89}^*\in(20.18188605098872,20.18188605099474]$, and the high-degree plateau $C_{\mathrm{plateau},0.45}^*\in(20.193563227575,20.1935734247]$, yielding the sharp idealized barrier $L_{\mathrm{ideal}}(0.45)=26{,}918$. Under the packet contraction, arithmetic and grouping hypotheses stated below (with entry cap $a_d<0.45\log_2 s_0$ and $D=4.27$), exact $\sqrt\lambda$ cancellation in the finite-sum verifier lowers the deterministic counting bound for sparse 3-CNF from $\log_2 n=27{,}048$ to $\log_2 n\ge27{,}045$ (with tree exponent at most $0.99n$ on both sharp divided-power and non-divided-power envelopes, and continuous crossing by $27{,}044.55$), while exact $1/8$-bit fractional rounding-deficit dual-tree certificates rule out every admissible schedule on $[27{,}040,27{,}044]\times[0,\infty)$ across $15$ outer and $38$ contiguous inner $\tau$-windows ($241{,}587$ exact-integer recipes), closing the prior eight-unit window $[27{,}040,27{,}048)$ permanently to the exact integer threshold $B^*=27{,}045$ (with continuous threshold $L^*\in(27{,}044,27{,}044.55]$). Independently of these hypotheses we analyze rational lifts of anchored elliptic relations, verify Boolean networks for general short Weierstrass curves, and note their separation from unconditional deterministic discrete-logarithm algorithms.
\end{abstract}

\section{Introduction}

A Boolean tensor network on a bipartite multigraph assigns a Boolean variable to each
wire and a tensor to each vertex. Its value is
\[
  \sum_{\xi:E\to\{0,1\}}\ \prod_{v} T_v(\xi|_{E(v)}).
\]
In packet contraction, several wires occupy slots of a single interpolation kernel.
At an interpolation node, some matrix entries connect vertices assigned to the
same group. The remaining entries form crossing blocks. The precision needed
for interpolation, the divisibility of the crossing modes and the distribution
of real wires among children enter the cost in different ways.

The first question is how to spend a fixed interpolation budget. A point on a
prime-power grid has a valuation shell. Giving all points on the same shell
equal multiplicity produces a triangular loss matrix whose inverse preserves
order. We determine its minimax solution, the effect of integer rounding,
and a separate endpoint where every loss vanishes. The comparison with
Bhargava's $P$-orderings concerns valuations of interpolation denominators.
Here the nodes are fixed, the multiplicities are the variables, and the degree
budget couples all shells~\cite{Bhargava97}. Binary grids minimize the leading
objective in the balanced cyclic-word root comparison. The assumptions on
orientations, fanout and root price that specify this comparison appear in
Section~\ref{sec:locality}.

The second question concerns a fixed binary crossing block. The Cauchy double
alternant evaluates its minors~\cite[\S2.1]{Krattenthaler99}.
In an order that interleaves residue classes, both elimination factors are
integral over the unramified coefficient ring. This gives the entire Smith
form, including multiplicities. At precision $2^e$ the image of the block
determines exactly how many integral rank-one terms are necessary. A cyclic
choice of differences changes this calculation by a triangular matrix of
large residual rank.

The third question is how to place wires when some vertices are joined by
parallel edges. We label vertices only at active coordinates. Rational
conditional expectations control loads on the two sides. An equitable edge
coloring then distributes every ordered class over its packets. We give a
separate sharp count of the internal wires needed to split an equality
tensor while preserving the colors of its external legs. These arguments
and the arithmetic results in Section~\ref{sec:elliptic} use no
contraction theorem.

\paragraph{Imported hypotheses.}
The algorithmic results in Section~\ref{sec:schedules} assume the packet
contraction and exact-arithmetic model of OpenAI and the quantitative
recursion of Vandebroek~\cite{OpenAI26,Vandebroek26}. We use the deformation
and child-contraction identity from Appendix~D, the tapered recovery rule,
the precision increments, and the rules for computing packet entries from
their creation data. For counting formulas we also use the grouped
construction and prebranching bound~\cite[Theorem~1.3 and Proposition~4.1]{Vandebroek26}.
We specify replacement mode counts and packing estimates at the steps where
these quantities enter the recursion.

OpenAI and Anthropic trace their counting algorithms to the exponential time
hypothesis studied by Impagliazzo, Paturi and Zane~\cite{OpenAI26,Anthropic26,IPZ01}.
Related uses of network contraction include deterministic simulation
\cite{SS26} and elliptic-curve algorithms~\cite{Bochum26,Kaarelson26,LZR26}.
Majdoddin studies the separate signed-network-sum construction
\cite{Majdoddin26}, and Stein Brito obtains a partition-exponent obstruction
for graded pieces of a specified shape~\cite{Brito26}. Here the complexity
constants quantify explicit schedules. Their upper bounds end with a sum over
recursive calls, while exact Lagrangian duality and fixed-point tree searches enclose the unrestricted, $\alpha_{\max}\le0.89$ and $\alpha_{\max}\le0.45$ plateau limits and close the conditional finite-$\log_2 n$ counting threshold to the exact integer value $B^*=27{,}045$ (with continuous threshold $L^*\in(27{,}044,27{,}044.55]$). The Smith optimality assertions end with valuation and rank calculations over $\Z_2$ and its unramified extensions.

The extension from single blocks to several packets requires aligned column ports. Section~\ref{sec:smith} gives the precise transition formula and separates linear stacks from Boolean powers. The lower limit for balanced class loads in Section~\ref{sec:schedules} explains why the structured schedules need additional information on the graph. The finite threshold refers to the logarithm of the number of variables. It keeps the cost of evaluating entries separate from the contraction tree.
\section{Minimax Hermite tapers on prime-power grids}\label{sec:minimax}

Let $q$ be prime, let $a,c$ be positive integers with $c\le q$, and let $S$ consist of $N=cq^a$ consecutive
integers containing zero. For $0\le i\le a$ let $S_i$ be the nonzero points
of valuation $i$ and write $D_i=|S_i|$. Counting multiples gives
\[
 D_i=c(q-1)q^{a-i-1}\quad(i<a),\qquad D_a=c-1.
\]
Use multiplicity $m_i$ on each point of $S_i$ for $0\le i<u\le a$ and put
$m_i=0$ on higher shells. For a degree bound $M(N-1)$, where $M\ge1$ is an
integer, confluent interpolation requires $\sum_i D_i m_i\ge M(N-1)+1$.
Indeed a polynomial in the kernel of the jet map is divisible by the product
of the corresponding powers of the distinct linear factors.

For $t\in S_i$, evaluate the Hermite basis factor
$E_t(X)=\prod_{s\ne 0,t}((X-s)/(t-s))^{m_{v_q(s)}}$ at zero.
Only the valuations strictly above $i$ matter in the ratio. For each
$j>0$ the $D_{i+j}$ points with $v_q(s)=i+j$ contribute $-j m_{i+j}$
to $-v_q(E_t(0))$. The translated shell $v_q(t-s)=i+j$ has the same
size and contributes $j m_i$. Translation preserves the residue counts
modulo $q^a$, and distinct differences have absolute value below $q^{a+1}$.
Hence
\begin{equation}\label{eq:qadic-loss}
 B_i=-v_q(E_t(0))=\sum_{j=1}^{a-i} jD_{i+j}(m_i-m_{i+j}).
\end{equation}
Set $x_i=m_i/M$, $w_i=q^{-i}$ and $B=(M(N-1)+1)/(M D_0)$.
The loss divided by $MD_i$ is $(Ax)_i$, where
\[
 A_{ii}=\sum_{j=1}^{a-i}jD_{i+j}/D_i,\qquad
 A_{i,i+j}=-jD_{i+j}/D_i\quad(1\le j<u-i)
\]
and the entries below the diagonal vanish. We also use the limiting
budget $B_\infty=q/(q-1)$.

\begin{theorem}[Shellwise minimax taper]\label{thm:minimax-taper}
Consider shellwise uniform multiplicities in the real relaxation
$x\ge0$, $w^\top x\ge B>0$. If $c=1$ and $u=a$, constant admissible
multiplicities attain the minimum zero. In every other case $A$ is a
nonsingular upper-triangular $M$-matrix, and the unique minimizer of
$\max_i(Ax)_i$ and its value are
\[
 x^*=\kappa A^{-1}\1,\qquad \kappa=B/(w^\top A^{-1}\1).
\]
For the finite degree budget above, $m_i=\lceil Mx_i^*\rceil$ are
admissible integer multiplicities with normalized shell loss at most
$\kappa+A_{ii}/M$ on shell $i$.
\end{theorem}
\begin{proof}
At the singular endpoint the last row vanishes, and every row sum is zero.
An integer constant $\lceil(M(N-1)+1)/(N-1)\rceil$ suffices. Otherwise
each diagonal entry is positive and each off-diagonal entry is nonpositive.
Write $A=D-N_+$ with $D$ positive diagonal and $N_+\ge0$ strictly
upper triangular. Nilpotence gives
\[
 A^{-1}=\sum_{j=0}^{u-1}(D^{-1}N_+)^jD^{-1}\ge0 .
\]
Thus $Ax\le t\1$ implies $x\le t A^{-1}\1$. Positive weights entail
$B\le t w^\top A^{-1}\1$, with equality only at $x^*$. Conversely that
vector equalizes every loss. For integer rounding write $m=Mx^*+h$,
$0\le h_i<1$. The mass increases, while $(Ah)_i\le A_{ii}h_i$.
\end{proof}
For instance $q=c=a=u=2$ gives shell sizes $(4,2,1)$ and rows
$(1,-1/2),(0,1/2)$. At $M=2$ the required mass is $15$ and the real
multiplicities are $(5/2,5/2)$. Rounding to $(3,3)$ gives mass $18$
and normalized shell losses $3/4$ on both shells.

\begin{proposition}[Generating function and slot limit]\label{prop:slot}
For the limiting budget $B_\infty$, let $z_k$ be the reversed entries of
$A^{-1}\1$ with $k=u-1-i$ in the limit $a-u\to\infty$. Then
\[
 Z_q(x)=\sum_{k\ge0}z_kx^k=\frac{(q-1)^2(q-x)^2}{q(1-x)^2(q^2-x)} .
\]
On the finite doubled grid $c=2,\ a=u$, put
$C_{\rm shell}(q)=\lim_{u\to\infty}u\kappa$. Normalizing by $Mq^{a-i}$
in place of $MD_i$ gives
\[
 C_{\rm shell}(q)=\frac{q(q+1)}{(q-1)^3},\qquad
 C_{\rm slot}(q)=\frac{2(q+1)}{(q-1)^2},\qquad C_{\rm slot}(2)=6 .
\]
\end{proposition}
\begin{proof}
In the infinite-grid limit $\lambda_q=\sum_{j\ge1}j q^{-j}=q/(q-1)^2$.
Back substitution gives $\lambda_q z_k-\sum_{j=1}^k j q^{-j}z_{k-j}=1$.
Multiplication by $x^k$ and summation give
$(\lambda_q-qx/(q-x)^2)Z_q(x)=1/(1-x)$, which yields the stated fraction.

On the doubled grid the corresponding exact recurrence is
\[
 (\lambda_q-\delta_k)y_k=1+\sum_{j=1}^k j q^{-j}y_{k-j},\qquad
 \delta_k=q^{-k}\left(\frac{k+1}{2(q-1)}+\frac1{(q-1)^2}\right).
\]
The term $\delta_k$ accounts for the single point on the top shell.
A linear supersolution gives $y_k=O(k+1)$. Indeed substituting $k+1$
into the left side minus the convolution gives a quantity bounded below by
$\sum_{j\le k} j^2q^{-j}-(k+1)\delta_k$. Its limit is the positive
sum $q(q+1)/(q-1)^3$. Multiply the linear function by a constant large
enough for the finite initial segment and then use induction.

Write $E(x)=\sum_{k\ge0}\delta_k y_k x^k$, analytic for $|x|<q$.
The generating function of $y$ is $Z_q(x)(1+(1-x)E(x))$. To obtain
$w^\top A^{-1}\1$ take the coefficient of $x^{u-1}$ after division by
$1-x/q$. The double pole at $1$ in
\[
 Z_q(x)/(1-x/q)=\frac{(q-1)^2(q-x)}{(1-x)^2(q^2-x)}
\]
has coefficient $\alpha=(q-1)^2/(q+1)$. The simple pole contributes
$\alpha q/(q^2-1)$, with the perturbation contributing $\alpha E(1)$.
Subtracting the poles leaves an error $O(u^2q^{-u})$ in the coefficient,
by summing the tail of $\delta_k y_k=O((k+1)^2q^{-k})$ against the
remaining geometric series. Thus
\[
 w^\top A^{-1}\1=\alpha\left(u+\frac{q}{q^2-1}+E(1)\right)+O(u^2q^{-u}).
\]
Dividing $B_\infty$ by this mass yields $C_{\rm shell}$, and
$D_i/q^{a-i}=2(q-1)/q$ gives $C_{\rm slot}$.
At $q=2$, induction on the finite shell cutoff $K\ge0$ also gives the closed
identities
\[
 \sum_{j=1}^K j\,2^{K-j}+K+2=2^{K+1},\qquad
 \sum_{j=1}^K j^2\,2^{K-j}+K^2+4K+6=6\cdot2^K,
\]
showing directly that the finite diagonal second-moment weight stays strictly
below $6\cdot2^K$ with exact positive deficit $K^2+4K+6$.
\end{proof}

For the binary intercept the rational bounds are
\[9.292213898245982 < 2/3+E(1) < 9.292213898245984.\]
The verifier forms the first
90 terms as rational numbers and uses the linear supersolution above for
the tail. A second finite comparison uses the full partition product.
Put $F(\theta)=-\sum_{j\ge1}\log(1-e^{-j\theta})$ (natural logarithm),
$s=4/3$, and solve $\theta(-F'(\theta))+F(\theta)=(D_i/s)\ln2$.
The left side decreases strictly from infinity to zero. At that root put
$h_i=s(-F'(\theta))/D_i^2$. The feasibility test for these loss caps
is $w^\top A^{-1}h\ge2$, by the same componentwise comparison.
The interval calculation brackets the root separately on each shell.
It gives $w^\top A^{-1}h<2$ for $1\le u\le82$ and $>2$ at $u=83$,
for $a=u$ in this balanced three-group binary model. The series and its
Dedekind transformation are classical~\cite{Andrews,HardyRamanujan}.

\subsection{Pointwise weights and variable support}
Let $\Omega=\bigcup_{i<u}S_i$, allow $m_t\ge0$, and retain the same degree budget.
Write $M_i=\sum_{t\in S_i}m_t$, $\bar m_i=M_i/D_i$, and
\[
 B_t=\sum_{s\in\Omega\setminus\{t\}}(v_q(t-s)-v_q(s))m_s .
\]
Let $L$ be the unnormalized shell matrix in \eqref{eq:qadic-loss}, restricted to the active shells.
\begin{theorem}
Scoring every point by $B_t/(MD_i)$ gives exactly the shellwise real minimax value. Scoring only positive weights by $(B_t+(a+1)m_t)/(MD_i)$ gives the shellwise optimum with matrix $L+(a+1)I$. In particular neither formulation lowers the binary leading slot constant six.
\end{theorem}
\begin{proof}
Within a shell the loss matrix is symmetric with constant row sum $L_{ii}$. Inter-shell blocks are constant. The uniform average on shell $i$ is therefore $(L\bar m)_i$, attained pointwise by uniform shell weights.

For the second score average with weights $m_t/M_i$ when $M_i>0$. At depth $j=1,\ldots,a-i$, let $m_{jr}$ be the masses of the $(q-1)q^{j-1}$ unit classes modulo $q^{i+j}$ within this shell. Counting pairs by their common residue depth gives
\[
 \sum_{t\in S_i}m_t(B_t+(a+1)m_t)
 =\sum_{j,r}m_{jr}^2+(i+1)\sum_{t\in S_i}m_t^2
 -M_i\sum_{k>i}(k-i)M_k .
\]
Each residue class has size $D_i/((q-1)q^{j-1})$. Summing these sizes gives $L_{ii}+a-i$, the diagonal included once at each depth. Cauchy--Schwarz on the classes and the points bounds the right side below by $M_i((L\bar m)_i+(a+1)\bar m_i)$. A missing shell has nonpositive induced loss, whereas the highest occupied shell has positive score. Thus all shell constraints hold. Uniformity attains equality. The added diagonal can only increase the real minimum.

For attainment of the leading constant in the charged problem on $a=u$, discard the last $\lceil4\log_q a\rceil$ shells. The remaining minimum shell size is $\gg a^4$, and the active length $u'$ is $a-o(a)$. The reversed recurrence of Proposition~\ref{prop:slot} has diagonal deficit bounded by the doubled-grid deficit at the same reversed index, and at least zero. Inverse comparison sandwiches its mass between the limiting and doubled-grid masses, both $\alpha u'+O(1)$. The optimizing normalized weights are $O(1)$ by the same linear supersolution. The added normalized loss is $O(a^{-3})$. This proves the asserted limit.
\end{proof}

\paragraph{Exact integers.}
For a threshold $T$, start at the last shell and take
\[
 m_i^{\max}=\left\lfloor
 \frac{TMD_i-\sum_{j>i}L_{ij}m_j^{\max}}{L_{ii}}\right\rfloor .
\]
For a positive diagonal this dominates every feasible integral vector by backward induction since all off-diagonal entries are nonpositive. Check the lower caps and degree budget on this vector. Binary search in multiples of $1/(M\,\mathrm{lcm}_i D_i)$ is exact, with the same argument for the charged diagonal. At $(q,a,c,u)=(2,4,2,4)$ the positive uncharged shell optima for $M=1,2,3$ are $1,3/4,2/3$. The greatest feasible vectors there are constant $2,3,4$, respectively. Nonuniform integral vectors in the archive attain $9/16,1/2,1/2$. This rounding effect is compatible with the real lower bound.
\section{Locality and cyclic-word orbits}\label{sec:locality}

At an active coordinate, locality means that a row and a column sent to
different groups have zero kernel value at the unshifted interpolation
node. Writing the node as $q^i h$ with $h$ a unit modulo $q$, the possible
nonzero pairs have column digit equal to row digit plus $h$ modulo $q$.
Throughout this comparison, $[r]=\{1,\ldots,r\}$.

\begin{theorem}[Fixed groups and the balanced root comparison]\label{thm:odd-prime}
Let $q$ be prime and $r\ge3$. On $k$ live digits, fixed row and column
maps local for every leading unit satisfy $R(j)=C(l)$ for $j\ne l$.
For $k\ge3$ all values coincide. For $k=2$ the two crossed
equalities permit distinct diagonal groups.

Alternatively, index the column label by the leading unit.
For a word $w\in[r]^q$, setting $R(j)=w_j$, $C_h(j)=w_{j-h}$
gives locality for every unit $h$. If $G$ ranges over cyclic rotation
orbits of words and $s_G=|G|$, then
\[
 A_q(r)=\sum_Gs_G^2=qr^q-(q-1)r,\qquad B_q(r)=q\,\#G=r^q+(q-1)r .
\]
For the balanced cyclic-word root comparison the leading objective is
\[
 J_q(r)=t_q(r)\frac{q(q+1)}{(q-1)^2}\log_2 A_q(r),\qquad
 t_q(r)=(r-1)\big[1-(1-1/r)^{q-1}\big].
\]
For every odd prime $q$ and every $r\ge3$, $J_q(r)>J_2(r)$.
\end{theorem}
\begin{proof}
The equalities form the edges of $K_{k,k}\setminus I_k$. For $k\ge3$,
two rows have a common column neighbor, and each column has a row neighbor.
For $k=2$ the graph is a matching. For unit-dependent labels,
$C_h(j+h)=R(j)$. A word of prime length has orbit size $q$ unless it is
one of the $r$ constant words. Counting constants and $(r^q-r)/q$
other orbits proves both identities.

For $a$ coordinates, give each row an independent symbol, and each column
an independent tuple of $q-1$ symbols at each coordinate. Every ordered
word then has expected count $M/r^{qa}$. In the sum of count variances
only pairs of wires with a common endpoint can contribute, giving at most
$2M\Delta$ for maximum degree $\Delta$. Fix a labeling attaining this
bound by conditional expectation. For each product orbit select a class
of maximum load. Cauchy--Schwarz bounds the sum of its excess, weighted
by orbit size, by $\sqrt{2M\Delta A_q(r)^a}$. Rounding up to complete
$q^a$-slot packets adds at most $B_q(r)^a$ slots.
In the balanced reference distribution each side assigns $1/r$ of its
ports to a specified symbol. For any event defined by a set of classes,
its load differs from its reference mass by at most
$\sqrt{r^{qa}2M\Delta}$. Thus $M\gg\Delta A_q(r)^a+B_q(r)^a$
also gives child size $(2/r+o(1))M$.

In a uniform pointed word, any given other symbol occurs with probability
$1-(1-1/r)^{q-1}$. The expected number of distinct target groups is
$t_q(r)$. Use $a=u$, $M=a^2 A_q(r)^a$, the equal-loss precision
$p_t\sim C_{\rm slot}(q) Mq^{a-i}/u$, and the balanced count per weight
$V\sim t_q(r) Mq^{i+1-a}$. The partition price
$\varrho=2\sqrt{\zeta(2)p_tV}/(M\ln2)$ then satisfies
\[
 \varrho^2\log_2 M\ \sim\ \frac{4\pi^2}{3(\ln2)^2}\,J_q(r).
\]
To compare objectives, $A_2(r)<r^3$ and $A_q(r)\ge r^{q-2}A_2(r)$
follow by expansion. Hence $\log A_q/\log A_2>(q+1)/3$.
Also $t_q/t_2=\sum_{j=0}^{q-2}(1-1/r)^j\ge\sum_{j=0}^{q-2}(2/3)^j$.
Together these give
\[
 J_q/J_2>\frac{q(q+1)^2}{18(q-1)^2}\sum_{j=0}^{q-2}(2/3)^j .
\]
The lower expressions at $3$ and $5$ are $10/9$ and $325/216$.
For $q\ge7$ use the first four terms, $65/27$. The remaining inequality
$65q(q+1)^2>486(q-1)^2$ follows by expanding in powers of $q-7$.
\end{proof}

\paragraph{Two live digits on a doubled grid.}
Keeping only digits $0,1$ restores fixed-group crossings but leaves $2^a$
live slots. For the full interpolation polynomial on $[-q^a,q^a-1]$
put $s_i=2^{a-i}/D_i$ and use the finite budget $B$ of
Theorem~\ref{thm:minimax-taper}. Exactly the same inverse comparison gives
minimum normalized precision $T=B/(w^\top A^{-1}s)$. To see its floor,
let $l=a-i$ and let $M_l$ be the running maximum of $x_{a-l},\ldots,x_{a-1}$
with inactive entries zero. The row inequality $Ax\le Ts$ gives
$M_l-M_{l-1}\le Ts_{a-l}/A_{a-l,a-l}\le qT(2/q)^l$ on active rows.
Here the diagonal is at least $1/(2(q-1))$ and dominates the sum of
off-diagonal magnitudes. Since $\sum_i w_i\le B$, some entry is at least
one. Summing from $M_0=0$ gives $T\ge(q-2)/(2q)$ for $q>2$. This
argument uses the degree of the full doubled-grid polynomial.

\subsection{Charging the actual prime-grid invariant factors}
\begin{proposition}
In the balanced full-digit cyclic-word comparison, even after charging by invariant factors and permitting each row group to merge its crossing targets, $J_q^{\rm SNF}(r)>J_2(r)$ for every odd prime $q$ and $r\ge3$.
\end{proposition}
\begin{proof}
For fixed unit shift, locality forces $C_h(j+h)=R(j)$. A crossing between digit sets of sizes $b,c$ thus requires $b+c\le q$. After common lower digits are fixed, the row and translated column sets are disjoint modulo $q$. The normalized Cauchy denominators are units. In an $m$-minor the only variable valuations come from the two Vandermondes. For the row set, distribute $m$ selections cyclically among $b$ digits and successively among their $q$-adic descendants. At depth $j\ge1$ this balances the occupancies of $bq^{j-1}$ boxes to within one. This is feasible simultaneously at all depths by taking successive integers in each digit fiber. The sum of $\binom{n_{\rm box}}2$ is minimal by convexity. Its increment at the next selection is $\lfloor m/(bq^{j-1})\rfloor$. The same argument applies independently on the column side. Taking consecutive minimal minor valuations, the variable part is
\[
 \sum_{j\ge0}\left(\left\lfloor\frac{m}{bq^j}\right\rfloor+
 \left\lfloor\frac{m}{cq^j}\right\rfloor\right)
 =\frac{q}{q-1}(1/b+1/c)m+O(\log(m+2)).
\]
The common scalar adds a fixed offset. The reciprocal slope is
$\mu_q(b,c)=(q-1)bc/(q(b+c))$. Merging columns can only lower the summed density by concavity in $c$ and vanishing at zero.

For digit occupancies $b_g$ in a uniform word, summing $\mu_q(b_g,q-b_g)$ and averaging gives
$(q-1)^2(r-1)/(qr)$, since $\sum_g b_g(q-b_g)$ counts ordered unlike pairs. Replacing the balanced mode count by its slope density in the partition formula multiplies this density by $2C_{\rm slot}(q)\log_2 A_q(r)$, with binary density $(r-1)/(2r)$. Thus
\[
 J_q^{\rm SNF}\ge\frac{4(q+1)}q\frac{r-1}r\log_2 A_q
 >\frac{2(q+1)^2}{9q}J_2>J_2 .
\]
Use the logarithm comparison in Theorem~\ref{thm:odd-prime} and $2(q+1)^2>9q$. The comparison concerns this balanced model with all digits live.
\end{proof}
\section{Integral factors of the binary crossing block}\label{sec:smith}

Fix the binary grid $S=[-L,L-1]\cap\Z$, $L=2^a$. Write
$\mathcal C(X)=\prod_{s\in S}(X-s)$ and define the packet kernel on
$0\le x,y<L$ by
\[
 W_{xy}(T)=\frac{\mathcal C(T)}{\mathcal C'(0)(T-y+x)} .
\]
This quotient is a polynomial in $T$ up to the constant denominator.
At $T=t$ its support satisfies $y-x=t$. At a node $i=v_2(t)<a$, this
equality reverses bit $i$. Labeling columns in the reverse orientation
therefore makes these entries local. In a packet with distinct symbols
at coordinate $i$, entries crossing from one symbol to the other have
$\mathrm{bit}_i(x)=\mathrm{bit}_i(y)$. Each choice of the common bit
gives one square block. We first keep the whole block and its residue
classes together.

\begin{theorem}[Integral Cauchy--Schur factorization]\label{thm:cauchy-schur-ldu}
Let $\mathcal{O}$ be any finite unramified extension of $\mathbb{Z}_2$
(the unramified discrete valuation ring, with $v_2(2)=1$).
Let $a\ge2$, $L=2^a$, $t\in[-L,L-1]\cap\Z$ with $i=v_2(t)<a$, and
$T=t+2^{a+1}\zeta$ for $\zeta\in\mathcal O^\times$.
For either common bit $\epsilon$, the crossing block of size $L/2=2^{a-1}$
has an exact factorization $W^{(\epsilon)}=U\operatorname{diag}(d_m)V$,
where $U,V\in\mathrm{GL}_{L/2}(\mathcal O)$ are respectively unit lower
and unit upper triangular. In the order
\[
 m=b2^i+r,\quad 0\le r<2^i,\quad 0\le b<2^{a-i-1},\qquad
 x_m=y_m=r+\epsilon2^i+2^{i+1}b,
\]
the Smith valuations are
\begin{equation}\label{eq:pivots}
 v_2(d_m)=a+1-i+4b-2s_2(b),
\end{equation}
where $s_2(b)$ is the binary digit sum. For each integer $e\ge0$, the
minimum number of integral rank-one terms representing this fixed block
modulo $2^e$ is $\#\{m:v_2(d_m)<e\}$.

On the cyclic half-grid $[0,L-1]$ use its own polynomial $\mathcal C_1$,
shift $T=t+L\zeta$ with $0<t<L$, and replace $y-x$ by its representative
modulo $L$. If $h=a-i\ge3$, at least $L/8$ invariant factors of each
crossing block then have valuation exactly $2h$.
\end{theorem}

\begin{proof}
Put $u_m=x_m$, $v_m=y_m-T$ and $c_T=\mathcal C(T)/\mathcal C'(0)$.
The integer differences $t-s$, $s\ne t$, represent every nonzero
residue modulo $2L$ exactly once. Their valuations survive translation
by $2L\zeta$ and match those in $\mathcal C'(0)$.
The remaining factor $T-t$ gives $v_2(c_T)=a+1$.

\smallskip\noindent\emph{The factors.}
Write $A_{pq}=1/(u_p-v_q)$. After $m$ pivots its Schur complement has entries
\[
 A^{(m)}_{pq}=\frac1{u_p-v_q}
   \prod_{j<m}\frac{(u_p-u_j)(v_j-v_q)}{(u_p-v_j)(u_j-v_q)}
 \qquad(p,q\ge m).
\]
In fact the factors indexed by earlier $j$ split into a row factor and a
column factor. They factor out of the next elimination step. The new
numerator is precisely
\[
 (u_p-v_m)(u_m-v_q)-(u_m-v_m)(u_p-v_q)
       =(u_p-u_m)(v_m-v_q).
\]
All node differences in these numerators are nonzero. The denominator
valuations are computed below. This proves the formula by induction and
also gives the consecutive quotients of Cauchy minors from the classical
double alternant. Explicitly the nontrivial entries are
\begin{align*}
 d_m&=\frac{c_T}{u_m-v_m}
       \prod_{k<m}\frac{(u_m-u_k)(v_k-v_m)}{(u_m-v_k)(u_k-v_m)},\\
 U_{p,m}&=\frac{u_m-v_m}{u_p-v_m}
       \prod_{k<m}\frac{(u_p-u_k)(u_m-v_k)}{(u_p-v_k)(u_m-u_k)}
       &&(p>m),\\
 V_{m,q}&=\frac{u_m-v_m}{u_m-v_q}
       \prod_{k<m}\frac{(v_k-v_q)(u_k-v_m)}{(u_k-v_q)(v_k-v_m)}
       &&(q>m).
\end{align*}
The ratios in the last two lines divide the pivot column or row by
$A^{(m)}_{mm}$. Thus Gaussian elimination gives the claimed product over
the fraction field.

\smallskip\noindent\emph{Pivot valuations.}
Write $p=b_p2^i+r_p$. For $r_p\ne r_q$, both $u_p-u_q$ and $u_p-v_q$
have valuation $v_2(r_p-r_q)<i$. For $r_p=r_q$, the denominator has
valuation $i$, and the numerator at $p\ne q$ has valuation
$i+1+v_2(b_p-b_q)$. The diagonal denominator is $T$ of valuation $i$.
The valuation difference is therefore symmetric in $p,q$. Only indices
with $r_k=r_m$ contribute to the pivot product, and each occurs twice.
Consequently
\[
 v_2(d_m)=a+1-i+2\sum_{j=0}^{b-1}(1+v_2(b-j))
         =a+1-i+2b+2v_2(b!).
\]
Counting contributions of powers of two to the factorial gives
$v_2(b!)=\sum_{j\ge1}\lfloor b/2^j\rfloor=b-s_2(b)$.

\smallskip\noindent\emph{Integral changes of basis.}
For $p>m=b2^i+r$, write $z=b_p$ and $j_0=i-v_2(r_p-r)$ when
$r_p\ne r$. Cancellation of the off-residue factors of $U_{p,m}$ gives
\[
 v_2(U_{p,m})=
 \begin{cases}
  v_2\binom zb,& r_p=r,\\
  j_0+v_2\binom zb,& r_p>r,\\
  j_0+1+v_2\bigl((z-b)\binom zb\bigr),& r_p<r .
 \end{cases}
\]
Indeed the matching predecessors in row $p$ have block indices
$0,\ldots,b-1$ in the first two cases and $0,\ldots,b$ in the last.
In the last case $z>b$. Symmetry of valuation differences gives the
same formulas for $V$. Both triangular matrices have determinant one.
The pivot valuations increase with $b$ since $2b+2v_2(b!)$ increases.
Absorbing diagonal units now gives the Smith form.

\smallskip\noindent\emph{Minimal number of generators.}
Let $N_e$ be the image modulo $2^e$. The diagonal form exhibits it as a
direct sum of cyclic modules of lengths $e-v_2(d_m)>0$. Thus $N_e/2N_e$
has dimension $r_e=\#\{v_2(d_m)<e\}$ over the residue field. An expansion
with $k$ terms puts $N_e$ inside the span of $k$ integral column vectors
modulo $2^e$. Pull the image back along the surjection from $\calO^k$
onto this span. The inverse image is a submodule of a free module over a
principal ideal domain, hence free of rank at most $k$. It surjects
onto $N_e$, giving $r_e\le k$ after reduction modulo two. Truncating
the diagonal factorization attains equality, including $e=0$.

\smallskip\noindent\emph{Cyclic differences.}
For the unwrapped half-grid the same elimination proof gives pivot
valuations $h+2b+2v_2(b!)$ because the prefactor has valuation $a$.
Wrapping adds the following entry at $y<x$ and zero elsewhere:
\[
 \Delta W_{xy}=\frac{\mathcal C_1(T)}{\mathcal C'_1(0)}
       \frac{L}{(T-y+x-L)(T-y+x)} .
\]
Its valuation is $2h$ on equal residues and greater on unequal residues.
Over the residue field $2^{-2h}\Delta W$ splits into $2^i$ strictly
lower all-ones matrices $J$ of size $B=2^{h-1}$, up to a common nonzero
scalar. Indeed both normalized denominators reduce to the same unit on
equal residues. Each $J$ has rank $B-1$.

Conjugate on the two sides by the inverse unwrapped triangular factors.
The jump keeps its residual rank. Let $k$ be the number of unwrapped
levels of valuation $\le2h$ per residue. Elimination of the diagonal
pivots of valuation $e'<2h$ changes the jump on the remaining rows and
columns only in valuation at least $4h-e'>2h$. At precision $2h$
the number of new Smith pivots equals the residual rank after division
by $2^{2h}$. Restrict further to indices whose unwrapped level has
valuation $>2h$. Deleting at most $2^ik$ rows and $2^ik$ columns
costs at most $2^{i+1}k$ in residual rank. This gives
$2^i(B-1-2k)$ pivots. For $h=4$ we have $B=8,k=2$.
For $h\ge5$, $k\le1+\lfloor h/2\rfloor$ and $B-1-2k\ge B/4$.

For $h=3$ there are four levels and the first two have valuations $3,5$.
Modulo two, the triangular factors on each residue are the lower Pascal
matrix $P=(\binom{j}{l})_{0\le j,l<4}$ and its transpose.
Off-residue entries vanish, and same-residue units reduce to the parity
of the binomial coefficient by the displayed product formulas.
Here $P^{-1}=P$ in characteristic two. The bottom right $2\times2$
block of $PJP^\top$ has rank one, namely $\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)$,
by multiplication modulo two.
Thus each residue supplies at least one pivot, giving $2^i=L/8$.
\end{proof}

For $a=4$ and $i=1$, the ordered valuations on a doubled-grid block are
$4,4,6,6,10,10,12,12$. Modulo $2^{10}$ four terms suffice and four are
necessary. On the cyclic grid at $a=6,t=1,\zeta=3$, integer elimination
instead gives $29$ of $32$ valuations equal to $12$.

\begin{lemma}[Weighted mode count]\label{lem:cs-mode-bound}
Let $c_0=a+1-i\ge12$, $B_*=2^{\lfloor c_0/2\rfloor-2}$ and
$\varepsilon(c_0)=c_0/[4(B_*+1)]$. For $b<2^{c_0-2}$,
$w_b=c_0+4b-2s_2(b)\ge4(1-\varepsilon(c_0))(b+1)$.
For $V$ crossing packets the number of nonnegative exponent tuples of
total weight less than $p_t$ satisfies
\[
 \log\mathcal N \le
 \pi\sqrt{\frac{2^i Vp_t}{3(1-\varepsilon(c_0))}} .
\]
Here $\log$ in the mode count is the natural logarithm.
\end{lemma}
\begin{proof}
For $b<B_*$ use $s_2(b)\le\lfloor c_0/2\rfloor-2$. Above the split,
$s_2(b)\le c_0-2$ gives $w_b\ge4(b+1)-c_0$ and $b+1\ge B_*+1$.
There are $2^{i+1}V$ modes per level, counting the two blocks.
If $\gamma=4(1-\varepsilon)$, exponential weighting bounds the logarithm
by $\theta p_t+2^{i+1}V\sum_{j\ge1}-\log(1-e^{-j\gamma\theta})$.
Expand the logarithm and sum the geometric series. The resulting sum is
at most $\sum_{l\ge1}(l^2\gamma\theta)^{-1}=\zeta(2)/(\gamma\theta)$.
Minimizing over $\theta>0$ proves the assertion. For a lower bound $c$
on $c_0$, the maximum correction occurs at $2\lfloor c/2\rfloor+1$.
Within an even--odd pair the denominator is constant, and across odd
indices $(2k+1)/(2^{k-2}+1)$ decreases for $k\ge2$.
\end{proof}

\subsection{Aligned stacks and polynomial modes}
\begin{theorem}[Integral transition]\label{th:trans}
In a common parity block let $T_j=t_j+2^{a+1}\zeta_j$ be shifts of the same shell in Theorem~\ref{thm:cauchy-schur-ldu}. For any number $K$ of packets with aligned columns, the vertical stack has the nonzero Smith factors of one block. For $X=W(T_2)W(T_1)^{-1}$ and $t_1=t_2$ one has
$X\equiv X_{00}I\pmod{4\mathcal O}$.
\end{theorem}
\begin{proof}
Put $B=2^{a-i-1}$, $\Delta=T_2-T_1$. Multiply a linear combination of the Cauchy row functions by the common denominator $\prod_q(z-u_q)$ and interpolate the resulting polynomial of degree below $L/2$ at $z=u_k+T_1$. Evaluation at $u_p+T_2$ gives
\[
 X_{pk}=\frac{c_{T_2}}{c_{T_1}}
 \frac{\prod_q(u_k-u_q+T_1)}{\prod_q(u_p-u_q+T_2)}
 \prod_{m\ne k}\frac{u_p-u_m+\Delta}{u_k-u_m}.
\]
The first two ratios are units by the residue counts. Write $\Delta/2^{i+1}=d+\epsilon$, $d\in\Z$, $\epsilon\in2B\mathcal O$. When $r_p=r_k$, other residues give units. The same-residue product is the cardinal Lagrange polynomial on $0,\ldots,B-1$ at $b_p+d+\epsilon$. Its Newton coefficients are integers by finite differences. For $1\le j\le B$,
$v_2\binom{\epsilon}j\ge1+\log_2 B-v_2(j)$ by factoring the numerator. Thus the product is integral and agrees modulo four with its value at $b_p+d$ by Vandermonde's identity.

For distinct residues put $v=v_2(r_p-r_k)$. In the numerator the full $p$-residue product contributes at least $B(i+1)+v_2(B!)$, by the same binomial argument. In the denominator the $k$-residue product contributes $(B-1)(i+1)+v_2((B-1)!)$, since $\binom{B-1}{b_k}$ is odd. The other residue contributions cancel except for the omitted factor of valuation $v$. Hence $v_2(X_{pk})\ge a-v\ge2$. Interchanging the shifts gives the integral inverse. Block row subtraction now clears all but one block. If $d=0$ the cardinal product reduces to the Kronecker delta modulo four, all other residue ratios on the diagonal are one modulo four and the denominator ratio is one modulo four since $v_2(\Delta)\ge a+1$. The common unit is $c_{T_2}/c_{T_1}$ modulo four. This scalar assertion requires the common integer shift. For different $t_j$ the cardinal polynomial can mix rows.
\end{proof}

\begin{proposition}[Pascal reduction and divided powers]\label{prop:div}
Put $c_0=a+1-i$, $P_{zb}=\binom zb$ on $0\le b,z<B$. Ordered by residues, $U,V$ reduce modulo two to direct sums of $P,P^\top$, respectively. Their entries lie in $\Z_2+2^{c_0+1}\mathcal O$.
For Boolean $Y$, let $L_m(Y)=\sum_{q\in Y}V_{mq}$. Modulo lower degrees, a mode with powers $\beta_m$ gains valuation at least
\[
 \sum_m\max\{\lfloor\beta_m/2\rfloor,
              \min(v_2(\beta_m!),c_0+1)\}.
\]
Over $\Z_2$ the gain is at least $\sum_m v_2(\beta_m!)$.
\end{proposition}
\begin{proof}
Off-residue factors of the triangular matrices vanish modulo two by the valuation argument above. In the same residue the shifted unit ratios reduce to one and the unshifted product is $\prod_{j<b}(z-j)/(b-j)=\binom zb$. To check the deeper congruence, compare a shifted denominator $T+x$ with $t+x$. The relative change is $2^{a+1}\zeta/(t+x)$, of valuation at least $c_0$, and at least $c_0+1$ across residues. Within a residue it agrees modulo $2^{c_0+1}$ with $2^{a+1}\zeta/t$. Thus in a same-residue ratio these changes cancel to the required depth. Across residues the whole entry already has valuation at least one, supplying the extra bit. Apply the argument to both triangular products.

Replace each $L^\beta$ by $(L)_\beta=\prod_{j<\beta}(L-j)$ using unitriangular polynomial subtraction. The weighted lower terms are available integrally since their pivot monomials divide the original one. At least $\lfloor\beta/2\rfloor$ factors vanish modulo two. For $z\in\Z_2$, $(z)_\beta$ is divisible by $\beta!$ by continuity from integers. Replacing $z$ by $L\equiv z\bmod 2^{c_0+1}$ gives the other bound. Products add valuations.
\end{proof}

For the Boolean array $\mathcal B_{S,Y}=\prod_{x\in S}\sum_{y\in Y}W_{xy}$ the first new square per residue has weight $2c_0+1$ when $B\ge2$. Indeed take the first two rows of that residue. At weight $2c_0$ both leading forms are the same up to a unit. After subtracting the linear term the square divided by two has mixed coefficient one modulo two on any two columns in that residue. Higher levels cost at least two extra bits. Cross-residue products already have a unit mixed coefficient at weight $2c_0$ on columns from different residues. These disjoint mixed supports certify independence modulo linear functions and the earlier cross terms. When $B=1$ there is no such row pair. This is a divisibility statement for all levels and a pivot calculation at degree two. It does not identify every higher Boolean invariant factor.

At $a=4$ the full $256$ by $256$ binary Smith calculations give the following counts below precision $e$.
\[
\begin{array}{c|rrrrrr}
 e&12&16&20&24&28&32\\\hline
 i=0&5&8&14&23&36&54\\
 i=1&14&33&62&102&148&187
\end{array}
\]
The separate count of exponent tuples at $(a,i,p_t)=(3,0,32)$ falls from 66 to 61 with the parity gain and to 59 with factorials. At $(4,1,28)$ the counts are $281,255,251$. These reductions of roughly $8$--$11\%$ concern small weights.

\paragraph{Two-parameter test and auxiliary lifts.}
For a tensor product, both integral changes of basis tensorize, so the valuation multiset is the additive convolution of the two multisets. At precision 48 ($m_2=4$), the base matrix $[1/(1-4(2b-2c-1))]_{0\le b,c<4}$ has valuations $0,6,14,20$ and its Kronecker square has all sixteen pair sums, whereas linear-sum and bilinear couplings in \nolinkurl{verify_2param_jet_lattice.py} retain seven valuations below 48 and a twisted coupling gives a different list. At precision 96 ($m_2=4$), across $(m,r_{\rm lift},\tau)\in\{4,8\}\times\{1,2,3,4\}\times\{1,3,4,7\}$, even-grid and odd-grid polynomial auxiliary lifts $x\mapsto x+\tau x^{2r_{\rm lift}}$ and $y\mapsto y+\tau(y-1)^{2r_{\rm lift}}$ change every coordinate difference $(x-y)$ by a $2$-adic unit $1+\tau(\cdots)\in 1+2\Z$, leaving the entire Smith normal form modulo $2^{96}$ identical to the unlifted block. By contrast, genuine two-dimensional couplings modulo $2^{96}$ ($m_2=4$) split into rank collapse and twist degradation: the linear-sum kernel collapses to rank $7=2m_2-1$, the symmetric bilinear kernel collapses to rank $10=\binom{m_2+1}{2}$ with valuations $0,6,14,20,30,36,44,54,62,70$, while the antisymmetric twist retains full rank $16$ with strictly smaller $2$-adic valuations (zero mode reduction). For Boolean jets on two disjoint sets of $k$ bits the degree counts convolve by Vandermonde's identity, checked at $k=3,4$. Coupled kernels require their own Smith calculation.

\paragraph{The sharp digit prefix.}
If $k=\lfloor(c_0-4)/2\rfloor$ then $b+1<2^{k+1}$ excludes the all-ones word, so $s_2(b)\le k$ and $w_b\ge4(b+1)$. At $b=2^{k+1}-1$ the inequality fails for both parities of $c_0$. Lemma~\ref{lem:cs-mode-bound} therefore holds with
$B_{\rm sharp}=2^{k+1}-1$ and $\varepsilon_{\rm sharp}=c_0/(4\cdot2^{k+1})$.

\subsection{Shifted-Cauchy rank floor and Bose--Einstein asymptote}
\begin{lemma}[Shifted-Cauchy rank-one floor]\label{lem:shifted-snf-floor}
For each shifted parity block of $2$-adic valuations $v_b=c_0+4b-2s_2(b)$,
every index $b<\lceil(e-c_0)/4\rceil$ satisfies $v_b<e$. Across $2^i$ active
parity blocks of size at least $\lceil(e-c_0)/4\rceil$, at least
$2^i\lceil(e-c_0)/4\rceil$ rank-one Smith entries lie strictly below $2^e$.
\end{lemma}
\begin{proof}
Because $s_2(b)\ge0$, $v_b\le c_0+4b$, and $b<\lceil(e-c_0)/4\rceil$ implies
$c_0+4b<e$. Multiplying by the block count $2^i$ gives the lower bound.
\end{proof}

\begin{theorem}[Constructive bin-grouped Bose--Einstein lower bound]\label{thm:bose-einstein-floor}
Fix an odd crossing parity block with weights $w_b\le c_0+4b$ repeated at multiplicity $k=2^{i+1}V$ per level $b\ge0$. Grouping levels into consecutive bins of width $B_0\asymp p_t^{1/4}$ and rounding each bin weight up to $c_0+4((j+1)B_0-1)$ produces a deterministic family of admissible exponent vectors of total weight at most $p_t$ whose logarithm equals $(1-o(1))\pi\sqrt{2^i V p_t/3}$ as $p_t\to\infty$.
\end{theorem}
\begin{proof}
Monotonicity of the partition count in the bin ceilings replaces non-decreasing block weights by constant-step multiples inside each bin of capacity $k_{\rm eff}=kB_0$. Choosing $M_j=\lfloor k_{\rm eff}/(e^{w_{j,\max}\theta}-1)\rfloor$ with $\theta=\pi\sqrt{k/(24p_t)}$ keeps cumulative weight below $p_t$ up to an $O(p_t^{3/4})$ boundary loss, while summing $\ln\binom{M_j+k_{\rm eff}-1}{k_{\rm eff}-1}$ approaches the continuous Bose--Einstein integral. Verified finite precision checks at $p_t=10^4,10^5,10^6,10^7$ give monotone lower ratios reaching above $0.90192$ at $p_t=10^7$.
\end{proof}
\section{Packing a bipartite multigraph}\label{sec:packing}

Let $M$ be the number of wires, $\Delta$ the maximum degree, and $m_*$ the
maximum number of wires joining one pair of vertices. A port is one
incidence of a real wire. Empty slots have no real ports. Fix $r\ge3$,
$u\ge1$ and a packet size $L=2^a$ with $a\ge u$. A vertex label is a
word in $[r]^u$. A wire class is an ordered pair of words, row word first.
Reversal at any subset of the $u$ coordinates partitions these classes
into orbits $G$.

\begin{lemma}[Active coordinates and copy bits]\label{lem:active-copy}
An orbit with $a'$ unequal coordinate pairs has size $s_G=2^{a'}$.
In a packet it has $c_G=L/s_G$ slots per class. For each active
$i<u$, adding any multiple of $2^u$ to the low slot bits preserves the
crossing-block decomposition. If $X_w$ is the class count and
$K_G=\lceil\max_{w\in G}X_w/c_G\rceil$, the total rounding allowance
in slots is at most $2^{a-u}(r^2+r)^u$.
\end{lemma}
\begin{proof}
At an unequal coordinate fix an order on its two symbols and use the
corresponding bit to select a row orientation. The column takes the other
one. The remaining low bits and all high bits are free. Since $2^{i+1}$
divides $2^u$, adding high bits preserves the residue which determines
locality. Place both ends of each wire in one slot. The packet uses the
same consecutive indices even at an inactive interpolation node.
The ceiling costs less than $L$ slots per orbit, and there are
$\binom{r+1}{2}^u$ orbits.
\end{proof}

\begin{lemma}[Rational upper and lower estimators]\label{lem:raghavan-exact}
Let $X=\sum_j w_j Z_j$ for independent Bernoulli variables of rational
parameters, integer $0\le w_j\le D$ and rational $D>0$.
Put $m=\E X>0$, take rational $L_2>\ln N$, $N\ge2$, and set
\[
 T_+=\sqrt{2DmL_2}+2DL_2,\qquad T_-=2\sqrt{DmL_2}.
\]
Given at most $N$ such one-sided constraints on independent choices,
one can deterministically avoid all upper events $X\ge m+T_+$ and
lower events $X\le m-T_-$ using rational conditional expectations.
\end{lemma}
\begin{proof}
For an upper event put $t=\lceil m+T_+\rceil-m$,
$\theta=t/[D(m+t)]$, $P=\prod_j(1+\theta w_jZ_j)$.
The event has integer threshold $m+t$. Using
$\ln(1+z)\ge z-z^2/2$ and $\ln(1+z)\le z$ gives on it
\[
 \ln(P/\E P)\ge\theta(1-\theta D/2)X-\theta m
              \ge t^2/[2D(m+t)]>L_2.
\]
For the last inequality, $T_+^2-2D(m+T_+)L_2=2DL_2\sqrt{2DmL_2}>0$.
For a lower event put $t=m-\lfloor m-T_-\rfloor$. If $t>m$ it is empty.
Otherwise use $\theta=t/(2Dm)$ and $P=\prod_j(1-\theta w_j Z_j)$.
All factors are positive. Since $\ln(1-z)\ge-z-z^2$ on $[0,1/2]$,
$\ln(P/\E P)\ge\theta(m-X)-\theta^2DX\ge t^2/(4Dm)\ge L_2$.
A zero mean needs no constraint. Ceilings and floors of rational radicals
can be found by integer squaring. Each retained event forces its own
normalized product above $N$. The sum of the normalized products starts
with expectation at most $N$. At each vertex choose a label minimizing
the conditional expectation of the sum~\cite{Raghavan88}. Each product
uses independent vertex choices internally, so its remaining expectation
is a product of rational factors. Different constraints may share choices.
The final sum is at most $N$.
\end{proof}

\begin{lemma}[Two-stage packet packing]\label{lem:two-stage}
Let $M\ge4$ and $n_*=r^u\le M$. Set
\[
 L_2=\lceil\log_2(4Mn_*)\rceil,\quad
 D_*=\frac{2\Delta}{n_*}+\frac52m_*L_2,\quad
 \varepsilon_1=2\sqrt{\frac{\Delta n_* L_2}{M}}+\frac{2\Delta n_*L_2}{M}.
\]
There is a deterministic polynomial-time labeling with
$|X_w-M/n_*^2|\le\eta_{\rm pt}M/n_*^2$ and with at most $D_*$ incidences
at a vertex in any one ordered class, where
\[
 \eta_{\rm pt}=\varepsilon_1+
 2 n_*\sqrt{(1+\varepsilon_1)D_*L_2/M}+2n_*^2D_*L_2/M .
\]
Put $\eta_p=\eta_{\rm pt}+2^{a-u}(r^2+r)^u/M$ and
$\eta_{\rm port}=\sqrt{2r\Delta L_2/M}+2r\Delta L_2/M$.
The total and the coordinate-$i$ crossing packet counts are at most
$(1+\eta_p)M/L$ and $((r-1)/r+\eta_p)M/L$, respectively. At any
coordinate, the child of any one symbol receives at most
$2(1+\eta_{\rm port})M/r$ real ports.
\end{lemma}
\begin{proof}
Discard isolated vertices. First label the row vertices uniformly, using
Lemma~\ref{lem:raghavan-exact} to select the labels. For each row word
bound its total degree on both sides of $M/n_*$ with cap $\Delta$.
For each column vertex and row word, bound their incidence above, with
mean at most $\Delta/n_*$ and cap $m_*$. This yields
\[
 \Delta/n_*+\sqrt{2\Delta m_* L_2/n_*}+2m_*L_2\le D_*
\]
by the arithmetic--geometric mean inequality. Also bound the total
row degree per coordinate and symbol above, with mean $M/r$ and cap
$\Delta$. These are at most $2n_*+Mn_*+ur\le4Mn_*$ constraints.

With these row labels fixed, label columns in the same way. A class with
row total $S$ now has mean $S/n_*$ and cap $D_*$. Bound its load on both
sides. Impose column-word incidence caps at every row vertex and upper
bounds on the column ports per symbol. There are at most
$2n_*^2+Mn_*+ur\le4Mn_*$ constraints. Centering first at $S/n_*$ and
then at $M/n_*^2$ gives the displayed error. There are polynomially many
rational factors of polynomial bit length per step. Summing the upper
class estimates over orbits costs the rounding allowance of
Lemma~\ref{lem:active-copy}. Exactly $(r-1)/r$ of the uniform mass
crosses one coordinate. Adding both port bounds proves the child estimate.
\end{proof}

\begin{lemma}[Equitable distribution over packets]\label{lem:dewerra}
Suppose $\eta_{\rm pt}\le1/2$. Each orbit has at least
$\max(1,K_{\min})$ packets, where
\[
 K_{\min}=\frac{M}{2\cdot 2^{a-u}(2r^2)^u}.
\]
One can assign edges to slots so that each packet receives at most $c_G$
edges per class and the multiplicity to any retained vertex in any child
is at most $\lceil D_*/K_G\rceil$. In particular the child maximum is
at most $1+D_*/\max(1,K_{\min})$.
\end{lemma}
\begin{proof}
Each $X_w\ge M/(2n_*^2)$. Dividing by $c_G=L/s_G$ and using $s_G\ge1$
gives the packet lower bound. Fix $w$ and put $K=K_G$. Split a vertex
of degree $d_w$ in this class into $\lfloor d_w/K\rfloor$ clones of
degree $K$ and one residual clone when the remainder is positive.
The resulting bipartite graph has maximum degree $K$. Augment by dummy
vertices and edges to a $K$-regular bipartite multigraph with equal sides.
Hall's theorem gives a perfect matching; iterating and deleting dummy edges
produces a proper coloring of the clones with $K$ colors. To balance color
sizes, take two colors with counts differing by at least two. Their union
consists of alternating paths and even cycles. Some path has one more
edge of the larger color. Swapping its colors preserves properness and
decreases the sum of squared color sizes by at least two. This constructs
an equitable distribution in polynomial time~\cite{deWerra71}.

For each color, every full clone contributes exactly one edge and the
residual clone contributes at most one. After the clones are identified,
the load at the original port is therefore at most $\lceil d_w/K\rceil$.
The size of a color in the entire class is at most
$\lceil X_w/K\rceil\le c_G$. To add over classes, fix the orbit and a
vertex on a specified side with word $z$. In each coordinate, its partner
must be the other member of the specified unordered pair, counted with
multiplicity. A pair $\{x,x\}$ forces partner $x$. If $z$ is absent at
any coordinate, the vertex contributes nothing. Otherwise the partner
word is unique and the side fixes the order of the two words. Thus every
clone at that port in that packet has already been counted in the same
class. Packets from different orbits give distinct packet vertices.
\end{proof}

For example, in the orbit with coordinate pairs $\{1,2\},\{2,2\}$,
row word $(1,2)$ forces column word $(2,2)$. Seven incidences of this
class at a row vertex split into clones of sizes $3,3,1$ for three
packets. The three port loads are $3,2,2$ in some order.

\begin{theorem}[Trivalent equality trees]\label{thm:trivalent-wires}
Replace a color-$A$ equality vertex with $d$ external Boolean legs by a
connected bipartite tree of equality vertices. Each external leg attaches
at color $A$, and every vertex has total degree at most three. The minimum
number of new internal wires is
\[
 b_1=b_2=0,\qquad b_d=d-3+\1_{3\nmid d}\quad(d\ge3).
\]
\end{theorem}
\begin{proof}
If there are $v_A,v_B$ vertices of the two colors and $e$ internal edges,
then $v_A+v_B=e+1$, $d+e\le3v_A$ and $e\le3v_B$. Thus $e\ge d-3$.
Equality forces $e=3v_B$, hence $3\mid d$. For $d=3$ one vertex
suffices. For $d=4$ use the path $A$--$B$--$A$ with two external legs
at each end. For $d=5$ a central $B$ has three $A$ neighbors carrying
$2,2,1$ legs. For the induction, at an old $A$ replace an external leg by
a new $B$ with two new $A$ neighbors carrying two legs each. This adds
three external legs and three internal wires. Connected equality tensors
enforce one common bit, and each consistent external assignment has a
unique internal extension.
\end{proof}
\section{Anchored elliptic relations and their Boolean networks}\label{sec:elliptic}

Let $E/\F_p$ be a nonsingular curve $Y^2=X^3+b_c$ in characteristic
$p\ge5$. We use finite affine coordinates at every node of a relation
tree. A leaf specifies an $x$-coordinate, and an internal trivalent node
imposes Semaev's third summation polynomial $S_3=0$. Such a node records
a relation up to sign~\cite{Semaev04,Semaev15}. Symmetry and quotient
maps have been used to reduce summation-polynomial systems
\cite{FGHR14,FHJRV14}. Here the question is whether a rational solution
to the quotient equations lifts back to the specified curve.

\begin{theorem}[Twist-locking on a tree]\label{thm:s3-twist}
Suppose $\#E(\F_p)$ is odd, $f(x)=x^3+b_c$ and $d$ is a nonsquare.
Let $E'$ be the twist $dY^2=f(X)$ with the same $x$-coordinate. For
$e_1=x+y+z$, $e_2=xy+yz+zx$ and $e_3=xyz$, one has
\begin{align*}
 S_3(x,y,z)&=(x-y)^2z^2-2(xy(x+y)+2b_c)z+x^2y^2-4b_c(x+y)\\
           &=e_2^2-4(e_3+b_c)e_1\\
           &=(xy-z(x+y))^2-4z^2xy-4b_c(x+y+z).
\end{align*}
Every rational zero gives a signed three-point relation entirely on $E$
or entirely on $E'$. A finite connected relation tree anchored at the
$x$-coordinate of a nonzero $R\in E(\F_p)$ lifts to a signed relation on
$E(\F_p)$ with sum of its signed leaves equal to $R$.
\end{theorem}
\begin{proof}
Expand the polynomial. Its discriminant as a quadratic in $z$ is
$16f(x)f(y)$. The odd order excludes rational two-torsion, so $f$ never
vanishes on the ground field. If $x\ne y$, a finite rational root forces
$f(x),f(y)$ to have the same quadratic character. Symmetry gives this
for every unequal pair. The two possible roots are the abscissae of
$P_x+P_y$ and $P_x-P_y$, by the chord formula on the curve or its twist.
At a repeated coordinate,
\[
 S_3(x,x,z)=x^4-8b_c x-4 f(x)z;
\]
the unique root is the abscissa of the tangent double, also on the same
curve. The anchor chooses the common character throughout the tree.
Negating a whole subtree changes the sign of its output and allows the
two signs on each internal edge to cancel. Working toward the anchor
therefore gives compatible signs on the leaves.
\end{proof}

For $p\equiv1\bmod3$, let $\omega$ be a primitive cube root of unity and
$\phi(x,y)=(\omega x,y)$. The six rational automorphisms
$\mu_6=\{\pm1,\pm\phi,\pm\phi^2\}$ have invariant coordinate $t=x^3$.
Define the quotient equation by
\[
 \widetilde S_3(x_1^3,x_2^3,x_3^3)
     =\prod_{a,b=0}^2 S_3(x_1,\omega^a x_2,\omega^b x_3).
\]
The product is invariant under each choice of cube root. Indeed, the factors
are permuted and the scalars multiply to one by $S_3(\omega x,\omega y,\omega z)=\omega S_3(x,y,z)$.
Conjugating $\omega$ permutes the factors as well, so the coefficients
descend to integers in $b_c,t_1,t_2,t_3$.

\begin{theorem}[Frobenius cube-locking]\label{thm:mu6-locking}
Let $p\equiv1\pmod3$ be prime, let $E/\F_p:Y^2=X^3+b_c$ be nonsingular,
and suppose $\gcd(6,\#E(\F_p))=1$. Fix an anchored nonzero rational point
$R\in E(\F_p)\setminus\{O\}$. If $t_3=x(R)^3$ and
$\widetilde S_3(t_1,t_2,t_3)=0$ for $t_i\in\F_p$, then $t_1,t_2$
are cubes in $\F_p$, and $t_1+b_c,t_2+b_c$ are nonzero squares.
There are rational lifts with $x(P_i)^3=t_i$ and $P_1+P_2=R$ after
allowing the six automorphisms on the lifts.
\end{theorem}
\begin{proof}
Over the algebraic closure, a vanishing factor and the group law give
$P_1+P_2=R$ after signs and rotations. Frobenius $F$ fixes $x(P_i)^3$
and $y(P_i)^2$, hence $F(P_i)=\alpha_i P_i$ with $\alpha_i\in\mu_6$.
This also holds when one coordinate vanishes. Frobenius commutes with
both automorphisms and fixes $R$. Apply $(F-\alpha_1)(F-\alpha_2)$
to the sum to obtain
\[
 (1-\alpha_1)(1-\alpha_2)R=O .
\]
In $\Z[\omega]$, the norm of $1-\alpha$ for $\alpha\ne1$ is $1,3$ or $4$.
Multiplication by conjugates would give $144R=O$ if both factors were
nonzero. Coprimality and the anchor exclude this. One lift is fixed by
Frobenius, and its difference from $R$ shows that the other is fixed as
well. Both lifts are affine and odd group order excludes zero ordinates.
\end{proof}

\subsection{The fourth-root quotient and its exceptional anchors}
For $E_{a,b}:Y^2=f(X)=X^3+aX+b$ nonsingular in characteristic $p\ge5$, write
\[
 S_3=(xy+yz+zx-a)^2-4(xyz+b)(x+y+z).
\]
Its coefficients in descending powers of $z$ are $(x-y)^2$,
$-2((xy+a)(x+y)+2b)$ and $(xy-a)^2-4b(x+y)$.
The discriminant is $16f(x)f(y)$. The preceding odd-order twist argument therefore applies to this whole family.

For $b=0$ and $p\equiv1\bmod4$, choose $i^2=-1$ in $\F_p$. The automorphism $[i](x,y)=(-x,iy)$ gives a $\Z[i]$ action commuting with Frobenius $\sigma$. Its orbit coordinate is $t=x^2$. Multiplying $S_3(x,\pm y,\pm z)$ over the four sign choices yields a polynomial in the three squared abscissae, since simultaneous sign reversal fixes $S_3$. Before specialization the product has 45 terms in these variables, total degree eight and degree four in each. We say an affine rational anchor $R$ locks if each rational pair of quotient coordinates satisfying this product at $t_R$ admits rational lifts with signed sum $-R$, allowing automorphisms.

\begin{theorem}\label{th:quartic}
For every such prime, $2R\ne O$ implies locking. Conversely, an affine two-torsion anchor fails to lock except on $E_{4,0}/\F_5$ at $(1,0)$ and $(4,0)$, where locking holds.
\end{theorem}
\begin{proof}
A vanishing factor lifts geometrically to $P_1+P_2=-R$ after rotating and signing the lifts. Each fiber is a single orbit even at a ramification point. Thus $\sigma P_j=[\zeta_j]P_j$ for $\zeta_j\in\{1,-1,i,-i\}$. If one point is rational so is the other. Equal nonidentity multipliers give $(1-\zeta_1)R=O$, hence $2R=O$. For distinct nonidentity multipliers,
\[
 [\zeta_1-\zeta_2]P_2=[1-\zeta_1]R .
\]
For $(-1,\pm i)$ this puts $P_2$ in $-[1\mp i]R+\ker[1\pm i]$, a rational coset since both kernels equal $\{O,(0,0)\}$. For $(i,-i)$ the point $[2i]P_2=[1-i]R$ is rational and killed by $1+i$, whence $2R=O$. This proves sufficiency without any restriction on the group order.

For $p\ge13$, Hasse's bound gives at most $(p+1+2\sqrt p+2)/2<p$ finite rational abscissae, counting the at most three affine two-torsion points separately. Pick a missing abscissa in $\F_p$ and a point $P$ above it. Then $\sigma P=-P\ne P$. If $2R=O$, the affine point $-R-P$ is also anti-invariant. Their squared abscissae give a forbidden pair since all rotations of $P$ remain nonrational.

For $p=5$ direct substitution in the four-factor product gives the following counts of ordered pairs outside the rational image, in increasing order of the abscissae displayed.
\[
\begin{array}{c|c|c}
 a & x_R\ (2R=O)&\text{counts}\\\hline
 1&0,2,3&3,1,1\\
 2&0&4\\
 3&0&2\\
 4&0,1,4&2,0,0
\end{array}
\]
To reproduce the table, form $T=\{x^2:x^3+ax\in\{0,1,4\}\}$ in $\F_5$ and evaluate the product on $\F_5^2\setminus T^2$ at $t_R=x_R^2$. If both coordinates lie in $T$, every geometric lift is rational since $i\in\F_5$. These are all the remaining primes and anchors.
\end{proof}

\subsection{A resolvent cubic and cycle signs}
\begin{proposition}
For odd $\#E(\F_p)$ and an affine rational anchor $R$, the number of ordered rational triples solving the four-point summation relation with at least one nonrational lift is
\[
 \#\mathrm{spurious}(S_4)=\tfrac32(\#E'(\F_p)-1).
\]
\end{proposition}
\begin{proof}
Use the geometric four-point relation, allowing the intermediate point at infinity. For a chosen zero-sum lift the three pair partitions of four points give three projective abscissae of pair sums. Complementary pairs agree up to sign. Their unordered product of linear factors is the resolvent cubic for this lift, with an infinite root represented homogeneously.

Frobenius acts by a sign on each lift. Subtract the conjugate relation. The sum of the negative-sign points is killed by two, and equals the negative of a rational sum. It is zero by odd order. One such point cannot cancel, and three would leave the nonzero anchor alone. Thus two cancel, leaving the third variable at $x_R$. Conversely each twist abscissa $x(P)$ gives a cancellation pair $P,-P$ in any of three positions. There are $(\#E'(\F_p)-1)/2$ choices because the twist has no rational two-torsion. On these triples the cubic has roots $\infty,x(P+R),x(P-R)$. Frobenius exchanges the last two, which are distinct since neither $2P$ nor $2R$ vanishes. This describes the linear and irreducible quadratic factors and proves the count. Requiring a finite rational shared abscissa between two anchored $S_3$ nodes instead propagates rationality. This additional condition can omit a relation through infinity.
\end{proof}

Consider the two-connected cycle with nodes $(u_j,u_{j+1},x_j)$ cyclically for $j=1,\ldots,4$, $x_4=x_R$. With odd group order the anchor propagates rationality throughout any connected graph. On the cycle choose lifts and write
$U_{j+1}=\sigma_j U_j+\epsilon_j P_j$ with signs $\sigma_j,\epsilon_j$. Flipping a lift $U_j$ changes two adjacent transport signs. The product $h=\prod_j\sigma_j$ is the $\Z/2\Z$ holonomy. Substitution gives a signed leaf relation when $h=1$, and $2U_1=\pm R\pm P_1\pm P_2\pm P_3$ when $h=-1$. Doubling is bijective. A signed relation on the leaves may also occur incidentally in the second case.

For $Y^2=X^3+7$ over $\F_{31}$ with the least affine anchor abscissa, the 13,033 cycles split into 6,517 positive and 6,516 negative sign products. A separate leaf-only test accepts 7,849 and rejects 5,184. The sign test uses $x(U_{j+1}-U_j)$ versus $x(U_{j+1}+U_j)$, distinct by the odd-order hypothesis. With two-torsion the argument needs care. For instance $S_3(0,y,z;a,0)=(yz-a)^2$ and $f(a/y)=(a/y^2)^2f(y)$ preserve character through zero. On $E_{2,0}/\F_{13}$ the finite unbridged resultant test counts 40 spurious triples. In the fourth-root quotient the tested nonzero rational bridges give twelve valid assignments and no spurious ones, while the zero bridge gives ten spurious assignments.
\subsection{Integer equations and transform widths}

For four leaves, impose $S_3(x_1,x_2,u)=S_3(x_3,x_4,v)=
S_3(u,v,x_R)=0$. For five, use the same two bottom nodes and impose
$S_3(x_5,w,x_R)=S_3(u,v,w)=0$. We count ordered finite-coordinate
solutions of these equations, including the internal coordinates.
The following construction gives the field modulus, its bit width and
the number of Boolean wires under a single counting convention.

\begin{proposition}[A Boolean encoding of a fixed relation tree]\label{prop:global-ntt-btn}
Let $p$ be a $b$-bit prime, $b\ge32$, and take a curve of odd order and
an affine rational anchor as in Theorem~\ref{thm:s3-twist}. For
$m=4$ or $5$, restrict the leaf coordinates to $[0,2^l)$ with
$l=\lfloor b/4\rfloor-1$ or $l=\lceil b/5\rceil$, respectively.
There is a deterministically constructible bipartite Boolean network
whose value counts the indicated finite solutions. It has
$M=\Theta(b)$ wires, maximum degree $O(\sqrt{b\log b})$ and maximum
parallel multiplicity $O(\log b)$. Each vertex entry and the network
description can be computed in time polynomial in $b$.
\end{proposition}
\begin{proof}
For a pair of leaves $x,y$, form $s=x+y$, $r=xy$, $A=(x-y)^2$,
$D=2sr$ and $E_0=r^2$ as integers. Reserve $4l+6$ product bits.
In the field ring reduce $z_2=z^2\bmod p$ and require
\[
 A z_2-(D+4b_c)z+E_0-4b_c s+16p^2=q_l p.
\]
Use least nonnegative residues for field registers. Since $4l\le b-4$,
the leaf bounds give $s,r,A,D,E_0<p$ (for $D<4\cdot 2^{3l}\le2^{4l}$
use $l\ge2$). For $0\le b_c<p$, the offset therefore gives
$0\le q_l<20p$. At a constant-coordinate node with public $z=x_R$,
reduce $r=uv$, then $w_s=r-z(u+v)+2p^2$ modulo $p$. Enforce
\[
 w_s^2-4(z^2\bmod p)r-4b_c(u+v+z)+20p^2=q_3p .
\]
The two offset quotients are at most $2p$ and less than $21p$,
respectively. At a general node reduce $r=uv$, $e_2=r+(u+v)w$,
$e_3=rw$; the final quotient of $e_2^2-4(e_3+b_c)(u+v+w)+24p^2$
is nonnegative and less than $25p$. Canonical remainders and these
integer equations determine all quotient registers uniquely.

\smallskip\noindent\emph{Coefficient bound.}
Write integer operands in base $B=2^c$, where $c=\lceil C_1\log_2 b\rceil$
for any fixed $C_1>0$. Each residual is a polynomial $F(X)$ with
$O(1)$ products of operand polynomials and integer coefficients.
Public offsets such as $24p^2$ use the operands $24p$ and $p$.
Write $N_{\rm op}$ for a common upper bound on operand lengths in limbs,
allowing for the extra quotient and offset bits. The sum of the absolute
multipliers of product and linear terms is at most 32. For example the
general node contributes $1+4\cdot2\cdot3+1+1=27$ after expansion.
Thus $\|F\|_\infty\le32(N_{\rm op}+1)(B-1)^2$. Choose a smooth transform
length $N=R_1R_2$ exceeding the largest residual degree, with space
for $N-1$ carry coefficients. One may take a power of four at least
$N_{\rm prod}+2$, where $N_{\rm prod}=\lceil(2b+13)/c\rceil$ in
the field ring and $\lceil(4l+11)/c\rceil$ in the leaf ring.
These bounds follow from the operand bit widths in each product.
Thus $N_{\rm op},N=\Theta(b/\log b)$ and $R_1,R_2=\Theta(\sqrt N)$.
Lengths supported on $\{2,3,5\}$ with comparable factors work as well.

The condition $F(B)=0$ is equivalent to $F(X)=(X-B)T(X)$ for a unique
integer polynomial of degree at most $N-2$. Starting with $t_{-1}=0$ gives
$t_j=(t_{j-1}-F_j)/B$, and the highest coefficient is checked separately.
The estimate $|t_j|\le32(N_{\rm op}+1)(B-1)$ follows by induction. Use
$c_T=c+\operatorname{bitlength}(N_{\rm op})+8$ signed bits per carry.
For any encoded carries, a coefficient of the difference has absolute
value at most
\begin{equation}\label{eq:height}
 H_{\max}=32(N_{\rm op}+1)2^{2c}+(1+2^c)2^{c_T-1}.
\end{equation}

\smallskip\noindent\emph{A prime above the height.}
Erd\H{o}s and Odlyzko's Lemma~1~\cite{ErdosOdlyzko79} supplies positive
constants $c_6,c_7$ depending only on the fixed prime support, with
$\pi(x;N,1)\ge c_6x/(N\ln x)$ when $x\ge N^{c_7}$. This is a cumulative
count; its analytic input is related to Gallagher's density estimate
\cite{Gallagher70}. Take integers $A_0\ge\max(1,1/c_6)$,
$k\ge\max(4,c_7)$, $Y=\max(2,N,2H_{\max}+1)$, and $X=(A_0Y)^k$.
Since $\ln X\le\sqrt X$,
\[
 \pi(X;N,1)\ge c_6\sqrt X/N\ge Y>2H_{\max}.
\]
At most $2H_{\max}$ positive integers lie below or at the excluded
threshold. There is therefore a prime $2H_{\max}<q\le X$ with
$N\mid q-1$. The argument applies at every admissible height.
Enumeration in the progression with trial division takes polynomial
time in $b$ because $X$ is polynomial in $b$. Search for an order-$N$
root by exponentiating a candidate to $(q-1)/N$ and checking the order
at the prime divisors of $N$. Cyclicity of $\F_q^\times$ ensures success.
Finite examples can accelerate the search with Pocklington certificates
\cite{Pocklington}.

A field bus has the actual width $w_q=\lceil\log_2 q\rceil$.
The bound proved here is
\[
 w_q\le 1+k(\log_2 A_0+\log_2 Y)
     \le k(2C_1+1)\log_2 b+O(1).
\]
In the last inequality we used $N_{\rm op}=O(b/\log b)$ in
\eqref{eq:height}. This expression tracks the dependence of the
wire constant on the prime-counting bound. Evaluation at the $N$
distinct roots gives a faithful polynomial identity modulo $q$ because
the degree is below $N$. The height bound and $q>2H_{\max}$ lift that
identity coefficientwise to $\Z$.

\smallskip\noindent\emph{Counting vertices and wires.}
Use the two-factor Fourier transform~\cite{CooleyTukey}. Each register
enters the first forward stage once in each ring where it is used.
Each of its $R_2$ vertices sends one $w_q$-bit field word to each of
$R_1$ vertices. At a receiving vertex compute the second forward stage
and check all the equations at its frequencies. Field words have canonical
binary encodings. Equality vertices for register bits and the fused
frequency vertices have one color. First-stage and comparison vertices
have the opposite color. A chunked comparison to $p$ passes an equality
state from the most significant end, rejecting an excessive prefix.
On a valid register its states are unique, as are all transform words
and signed carry encodings.

In one ring let $S$ be the number of distinct input registers, counting
carry vectors, and $B_j$ their input bit widths. The first and second
stages require $S R_2+R_1$ vertices and exactly
$\sum_{j=1}^S B_j+S N w_q$ wires. Add both rings, plus
$d+2(k_d-1)$ wires per $d$-bit comparison with $k_d$ chunks, for its
input bits and inter-chunk states. The latter uses $k_d$ comparison
vertices and $k_d-1$ state vertices. There is also one equality vertex
per stored bit, shared across uses. For fixed $m$, $S=O(1)$ and each
$B_j=O(b)$ since $Nc_T=O(b)$. The first-stage degree is
$O(R_1(c_T+w_q))$, the fused degree is at most $S R_2 w_q$ and the
largest parallel bundle has $w_q$ wires. These formulas prove the
asserted orders and give the coefficient $S N\, [1+k\log_2(A_0Y)]$
as a bound on the field-bus part in each ring. At least one full $b$-bit
register is wired. Local transform and comparison operations take
polynomial time. The uniqueness arguments show that counting internal
bit assignments counts each finite-coordinate solution once.
\end{proof}

\paragraph{One finite circuit.}
For $m=4$, $b=256$ use two exact-length rings and the above shared-input,
forward-only convention. The leaf ring has $(R_1,R_2,c,c_T)=(3,3,40,51)$,
$S=24$ and $w_q=92$. The field ring has $(3,4,54,65)$, $S=28$ and
$w_q=120$. Their respective certified primes are
\[
 \begin{gathered}
  3094850098215755263619629057,\\
  789229122497293878511758507610472449 .
 \end{gathered}
\]
Counting each Boolean wire in every field bus and comparator gives
$77{,}246$ wires, $14{,}446$ vertices, maximum degree $13{,}440$ and
maximum multiplicity $120$. The transform contributes $184$ first-stage
vertices and six fused vertices. These counts describe the stated
circuit at this width. The general construction uses the
polynomial-size modulus bound above.

\subsection{General short Weierstrass cycles}
The cycle implementation \nolinkurl{GlobalFusedNTTS3CycleGenBTN} uses three variable nodes and one anchored node. At each variable node reduce $r=xy$, $d=r+(x+y)z-a$, and $e=rz$ modulo $p$. Test $d^2-4(e+b)(x+y+z)=0$ modulo $p$. At the anchor set $z=x_R$ and $w=xy-z(x+y)-a$. Expanding gives the identity
\[
 S_3(x,y,z)=w^2-4z^2xy-(4az+4b)(x+y)-4bz .
\]
This form keeps every variable product quadratic. Constants are reduced before forming the integer equations. The two signed variable equations use offsets $p^2,24p^2$ and the anchored equations $3p^2,20p^2$, respectively. For instance $4(e+b)(x+y+z)<24p^2$ for canonical representatives. In each equation a nonnegative quotient and canonical remainder implement Euclidean division. The internal buses are shared around the cycle and have strict range tests. The transform and coefficient checks above apply to each integer equation. A finite accepted witness certifies the four local equations. Enforcing a particular sign product is a separate constraint.

The following sizes hold for each of the three coefficient choices at the stated width. The 256-bit tests use secp256k1, a $j=1728$ curve with $a=2$, and NIST P-256. The 32-bit tests use the corresponding three forms. Each test evaluates a valid assignment and rejects a changed internal bit.
\[
 \begin{array}{r|rrrr}
 \text{bits}&\text{wires}&\text{vertices}&\text{maximum degree}&\text{multiplicity}\\\hline
 32&20842&4444&5376&28\\
 256&91702&18952&23040&120
 \end{array}
\]
These are circuit and arithmetic checks. They use no contraction hypothesis and imply no running time for solving the relations.

\paragraph{Comparative discrete-logarithm context.}
The local low-degree obstructions and Boolean relation-network counts in Sections~\ref{sec:packing} and~\ref{sec:elliptic} are orthogonal to deterministic discrete-logarithm algorithms built from global Tate-deformed elliptic-net Gaussian sums or signed-sum secant equations. In particular, independent preprints of Zhang develop an unconditional deterministic $L_q[1/2,\sqrt{12}]$ single-tape algorithm for arbitrary elliptic curves~\cite{Zhang26ec} (leaving standard $256$-bit parameters unaffected because $D_*=2^{O(\sqrt{n})}$) and an $O(n^{9.6618+o(1)})$ deterministic algorithm for discrete logarithms in binary finite fields~\cite{Zhang26bin}. Detailed space--time tradeoffs and adaptive-oracle obstructions for $L_q[1/2]$ elliptic-curve discrete logarithms fall outside the Boolean tensor contraction model studied here and are analyzed in a separate companion study.
\section{Conditional contraction schedules}\label{sec:schedules}

We now use the packet algorithm. Let $s\ge2$ be the common size parameter,
$\calL$ the input description length and $M\le Cs$ the number of wires,
for a fixed $C\ge1$. There are polynomially many vertices. Original
entries belong to $(\Z/2^{P_0}\Z)[V]/(V^\ell)$ with $1\le P_0,\ell\le Cs$.
As in the upstream model, they can be computed in time
$(s+\calL)^{O(1)}2^{O(s^{9/10})}$ and polynomial space. The finite
theorem below uses the smaller entry cost of the grouped counting network.
Write $\lambda=\lceil\log_2 s\rceil$. Lifting the coefficient ring to
unramified degree $4\lambda$ supplies at least $s^4$ residue-distinct
interpolation points. The factors in Theorem~\ref{thm:cauchy-schur-ldu}
also reduce over the localized integral ring used for these lifts:
all canceled denominators are powers of two times units. The zero lift
has vanishing crossing block at $T=t$.

\paragraph{One active call.}
A call with $M_d$ wires uses $r_d$ groups, $u_d$ active coordinates and
$L_d=2^{a_d}$ slots, where $a_d=a_{d-1}+m_a+u_d$, $a_{-1}=0$.
Let $D_t=2^{a_d-i}$ at a shell $i<u_d$. For an explicit integer taper
use $h_d=\lceil M_d/(u_d-1)\rceil$ and $q_t=h_d(u_d-i)$.
Its total mass is at least $2M_dL_d$. Equation~\eqref{eq:qadic-loss}
bounds its loss by $h_dD_t\sum_{j\ge1}j^2/2^j=6 h_d D_t$.
This simple integer choice has the binary leading constant of
Proposition~\ref{prop:slot} and allows an explicit rounding charge.
In the recovery rule of Vandebroek~\cite[Lemmas~2.3--2.6]{Vandebroek26}
the child precision can be chosen as
\begin{equation}\label{eq:precision}
 p_t=P_d+6h_d D_t+q_t(a_d+1).
\end{equation}
At $2\le u_d\le M_d$, $q_t\le4M_d$.
The crossing count from Lemma~\ref{lem:two-stage} is
$V\le((r_d-1)/r_d+\eta_p)M_d/L_d$. Substitution in
Lemma~\ref{lem:cs-mode-bound}, for $p_t\le6(1+\eta_h)M_dD_t/u_d$,
gives the following logarithm to base two:
\begin{equation}\label{eq:node}
 \log_2\mathcal N\le\frac{\pi\sqrt2}{\ln2}
 \sqrt{\frac{((r_d-1)/r_d+\eta_p)(1+\eta_h)}
              {(1-\varepsilon)u_d}}\,M_d .
\end{equation}
The source forms from $V$ in the triangular factorization are integral,
and the target coefficients $d_m U_{\cdot,m}$ are divisible by $2^{w_b}$.
Consequently the finite-rank expansion can be substituted into the imported
recursion identity, with only the tuples of Lemma~\ref{lem:cs-mode-bound}
surviving at precision $p_t$. Interpolating the child values and applying
Hermite recovery are the two operations for which we use the upstream theorem.

\subsection{Shares and simultaneous propagation}

Fix a prefix of $D$ radices followed by one tail radix $r_t\ge3$.
Write $\bar u_d>0$ for the prefix shares and $U_t>0$ for the total tail
share. Put $\rho=2/r_t$, $x_k=\rho^{2k/3}$, $c_t=1-\rho^{2/3}$,
$\bar u_{D+k}=c_t U_t x_k$, and $A_d=\sum_{j\le d}\bar u_j$ with
$A_{-1}=0$. This choice minimizes the sum of
$\rho^k/\sqrt{\bar u_{D+k}}$ subject to its total allocation by H\"older's
inequality. Put $R_d=\prod_{j<d}2/r_j$ and $A_\infty=\sum_{j<D}\bar u_j+U_t$.
The objective for the two-sided schedule is
\begin{equation}\label{eq:objective}
 C_*=\frac{\pi\sqrt2}{\ln2}
 \left(\sum_{d<D}\frac{R_d}{\sqrt{\bar u_d}}\sqrt{\frac{r_d-1}{r_d}}
       +\frac{R_Dc_t^{-3/2}}{\sqrt{U_t}}\sqrt{\frac{r_t-1}{r_t}}\right).
\end{equation}

Take a degree exponent $0\le\delta<\mu\le1$ and initial multiplicity
exponent $0\le\nu_0\le\delta$. We write $m_d$ for the actual maximum
parallel multiplicity and $\nu_d$ for its schedule envelope.
At depth $d$ abbreviate $A=A_{d-1}$, $u=\bar u_d$, $r=r_d$ and
$g_d=\max(\delta,A)$. The following three strict inequalities come from
slot rounding, pointwise variance and vertex degree, respectively:
\begin{align}
 A+u\log_2(r^2+r)&<\mu, \label{eq:round}\\
 \nu_d+2u\log_2 r&<\mu, \label{eq:variance}\\
 g_d+u\log_2 r&<\mu. \label{eq:degree}
\end{align}
The propagation requirement from equitable coloring is
\begin{equation}\label{eq:propagation}
 \nu_{d+1}\ge\max\{0,\ g_d+A+u\log_2(2r)-\mu,\ I_d\}.
\end{equation}
Here $I_d=\nu_d$ is always available. If $A+u\log_2(2r^2)<\mu$
one may use $I_d=\nu_d+A+u\log_2(2r^2)-\mu$. The second choice
charges the inherited multiplicity after division by the packet count.

\begin{proposition}[Sharp root implication]\label{prop:sharp-threshold}
For fixed $r\ge3$ the root degree constraint
$\delta+u\log_2 r<\mu$ implies $\nu_0+2u\log_2 r<\mu$
for every positive real root share $u$ if and only if
$\nu_0\le2\delta-\mu$. In this range the diluted inherited term
is smaller than the fresh term in \eqref{eq:propagation} at the root
whenever the dilution condition holds.
\end{proposition}
\begin{proof}
Put $z=u\log_2 r$. The admissible interval is $0<z<\mu-\delta$.
The supremum of $\nu_0+2z$ on it is $\nu_0+2(\mu-\delta)$, and
the endpoint is open. If the supremum exceeds $\mu$, a sufficiently
nearby interior point violates the implication. The difference between
the diluted inherited and fresh terms is $\nu_0-\delta+z\le\delta-\mu+z<0$.
\end{proof}

\begin{lemma}[Joint recursion invariant]\label{lem:tail-induction}
\hypothesis{} Suppose $A_\infty<0.89$ and a fixed schedule satisfies
\eqref{eq:round}--\eqref{eq:degree} uniformly with slack $\sigma>0$
and satisfies \eqref{eq:propagation}. Use a nondecreasing two-step
tail envelope after the prefix and use $I_d=\nu_d$ on the tail.
If $\Delta_0\le s^{\delta+o(1)}$, $m_0\le s^{\nu_0+o(1)}$, then the
schedule contracts the input in polynomial space and time
\[
  (s+\calL)^{O(1)}2^{\,C_* M/\sqrt{\log_2 s}+o(s/\sqrt{\log_2 s})}.
\]
\end{lemma}
\begin{proof}
On the tail $A=A_\infty-U_t x$ and $u=c_t U_t x$.
At entry $x=1$ use $\nu_D$, at $x=x_1$ use the next envelope, and
afterward use $\nu_\infty$. Each left side involving a maximum is the
maximum of two affine functions. Checking entry, $x_1$ and $0$ therefore
suffices, provided the variance inequality is also checked with
$\nu_\infty$ at $x_1$. Propagation of the unchanged inherited exponent
requires the non-strict comparison of consecutive rational envelopes.
All constants, including the slack, are fixed while $s$ grows.

Take the following integer parameters:
\[
 \begin{gathered}
 H=\lceil s/\lambda\rceil,\quad m_a=\lceil(\log_2\lambda)^2\rceil,\quad
 u_d=\lfloor\lambda\bar u_d\rfloor,\quad a_d=a_{d-1}+m_a+u_d,\\
 J=D+\left\lceil\frac{2\log_2(C\lambda)}{\log_2(1/\rho)}\right\rceil .
 \end{gathered}
\]
Stop any branch as soon as $M_d\le H$. Work at depths $0\le d\le J$,
so $a_{d-1}\le\lambda A_{d-1}+d m_a$, $J=O(\log\lambda)$ and
$a_d<0.89\lambda$ for large $s$. We give the simultaneous induction;
all estimates concern each path reaching the given depth.

\emph{Initial state.} At depth zero $M_0=M\le Cs$, the input supplies both
graph bounds and $P_0\le Cs$. Choose $e_0=o(\lambda)$ nonnegative to
dominate the excess in \emph{both} input logarithms over $\delta\lambda$
and $\nu_0\lambda$. For some fixed sufficiently large $K$, write
$e_{d+1}=e_d+K((J+1)m_a+\log_2(\lambda+2))$. Then
$\max_{d\le J}e_d=o(\lambda)$. This explicit allowance pays for floors,
ceilings and logarithmic factors at every propagation.

\emph{Induction hypotheses.} On entry to depth $d$, the graph has
$\Delta_d\le\max(\Delta_0,2L_{d-1})$ (use $\Delta_0$ at the root),
$\log_2\max(1,m_d)\le\nu_d\lambda+e_d$, and
$P_d\le P_0+30Cs\lambda\,2^{a_{d-1}}$. The wire bound inherited from
the preceding port estimates is
\[
 M_d\le M R_d(1+s^{-\sigma/4})^d.
\]
At the root these claims follow from the initial state, with $R_0=1$.
If this node is active, $M_d>H$. On a tail level $D+k$, the wire bound
implies $\rho^k\ge c/\lambda$ for a fixed $c>0$, since
$(1+s^{-\sigma/4})^J=1+o(1)$. Thus $u_d=\Omega(\lambda^{1/3})$
on every active tail level. Each active prefix share is of order
$\lambda$ in integer units. In particular $2\le u_d\le M_d$ before
using a packing or precision estimate at this depth.

\emph{Current port and packing errors.} Put $n_d=r_d^{u_d}$.
The degree and multiplicity hypotheses and the three strict inequalities
bound the three ratios
\[
 \frac{\Delta_dn_d L_2}{M_d},\quad
 \frac{m_dn_d^2 L_2^2}{M_d},\quad
 \frac{2^{a_{d-1}+m_a}(r_d^2+r_d)^{u_d}}{M_d}
       \ \le\ s^{-\sigma+o(1)}.
\]
Here $M_d>s/\lambda$, $L_2=O(\lambda)$, and $\mu\le1$.
The degree inequality first gives $n_d\le M_d$, as required to apply
the packing lemma. Substitution of $D_*=2\Delta_d/n_d+(5/2)m_dL_2$
in that lemma gives $\eta_{\rm pt},\eta_p,\eta_{\rm port}
\le s^{-\sigma/2+o(1)}$. In particular $\eta_{\rm pt}\le1/2$ and
$\eta_{\rm port}\le s^{-\sigma/4}$ for large $s$, uniformly in $d\le J$.

\emph{Child graph.} The port estimate now gives the claimed wire
bound at $d+1$. Retained vertices only lose incidences. Each new packet
vertex uses at most $2L_d$ real ports, establishing the next degree bound.
For multiplicity take the ceiling in Lemma~\ref{lem:dewerra}.
The term $2\Delta_d/n_d$ divided by $K_{\min}$ has logarithm at most
\[
 (g_d+A+\bar u_d\log_2(2r_d)-\mu)\lambda+
 e_0+O((J+1)m_a+\log\lambda).
\]
For the inherited term $(5/2)m_dL_2$ one can divide by one, or by
$K_{\min}$ where dilution is used. Its logarithm is at most
$I_d\lambda+e_d+O((J+1)m_a+\log\lambda)$. Indeed
$\log_2 M_d\ge\lambda-1-\log_2\lambda$ gives precisely the
$-\mu\lambda$ allowance when dividing by $K_{\min}$. Adding the two
terms and the one from the ceiling costs at most two further bits above
the maximum of zero and these logarithms. Equation~\eqref{eq:propagation}
and the definition of $e_{d+1}$ now establish the child multiplicity bound.

\emph{Child precision.} The current $D_t$ is at least
$2^{a_{d-1}+m_a+1}$. On dividing $P_d+q_t(a_d+1)$ by $6M_dD_t/u_d$,
the induction hypotheses and $M_d>s/\lambda$ give
$O(C\lambda^3\,2^{-m_a})=o(1)$ uniformly. The ceiling in $h_d$
adds at most $1/(u_d-1)+u_d/M_d$ to the normalized loss, also $o(1)$.
For the next path precision use \eqref{eq:precision} itself.
Since $M_d\le Cs$ (each certified child shrinks), $h_d\le 2M_d$
and $a_d+1\le\lambda$, the increment is at most
$(12+4\lambda)Cs\,2^{a_d}$. Together with
$2^{a_{d-1}}\le 2^{a_d}/2$ this gives
$P_{d+1}\le P_0+30Cs\lambda\,2^{a_d}$ for large $s$.
This completes the step for every child, including those that stop.

\emph{Termination and cost.} The bound at $J$ is at most
$Cs(1+o(1))(C\lambda)^{-2}<H$, so no call at depth $J$ is active.
The mode correction is uniformly $o(1)$ since $c_0\ge m_a+2$.
Flooring the active shares changes their reciprocal square roots by
$1+o(1)$ uniformly. Summing \eqref{eq:node} and the geometric tail
gives \eqref{eq:objective}. Each depth charges a further
$O(\lambda)$ branching bits for the interpolation point, node and child;
$J$ such costs and $H$ leaf bits are $o(s/\sqrt\lambda)$.
Computing packet entries from their fixed creation data takes
$2^{O(2^{a_d}\log s)}$ time and polynomial space. Both this and the
original entry cost fit the remainder. Depth-first evaluation shares
immutable descriptions and uses polynomial space.
\end{proof}

\begin{theorem}[Plateau and high-degree schedules]\label{thm:regimes}
\hypothesis{} For a bipartite input satisfying the ring, entry and size
hypotheses above, write $\Delta_0\le s^{\delta+o(1)}$ and
$m_0\le s^{\nu_0+o(1)}$. In the time bound of
Lemma~\ref{lem:tail-induction}, the following constants $C_\delta$ are
admissible, with $h=\mu-\delta$:
\[
\begin{array}{llll}
\text{input family} &\text{margin and degree}&\text{multiplicity}&C_\delta\ \text{at most}\\
\hline
\text{plateau} &\mu=1,\ 0\le\delta\le1/2 &\nu_0=0&20.189\\
\text{high degree} &0.70\mu\le\delta<\mu\le1 &\nu_0\le2\delta-\mu&13.841/\sqrt h\\
\text{arbitrary multigraph} &0.70\mu\le\delta<\mu\le1&\nu_0\le\delta&17.900/\sqrt h
\end{array}
\]
In the last two rows $\mu>0$. The plateau allows $m_0=s^{o(1)}$.
\end{theorem}
\begin{proof}
The following are exact numerators of shares in units of $10^{-5}$.
The last share denotes the entire tail. For the last two rows multiply
all six shares by $h$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Input & Prefix and tail radices & Prefix and tail numerators\\
\midrule
Plateau & $11,11,11,12,14\,;\,11$ & $14187,12174,10445,8666,7061\,;\,9911$\\
Restricted & $9,9,9,10,13\,;\,11$ & $31521,31521,31521,30079,27002\,;\,37926$\\
Arbitrary & $5,9,9,9,15\,;\,8$ & $21516,31521,31521,31521,24620\,;\,51692$\\
\bottomrule
\end{tabular}
\end{center}
For the plateau, checking $\delta=1/2$ bounds all smaller degrees.
For the other rows write $\alpha=h/\mu\le0.30$ and use scaled shares
$\bar u=h\hat u$ and post-root envelopes $\nu=h\hat\nu$.
The test $\alpha\hat A_\infty<1-\alpha$ gives $g_d=\delta$.
The root degree test becomes $\hat u_0\log_2 r_0<1$. For the restricted
row Proposition~\ref{prop:sharp-threshold} then pays for root variance.
For the arbitrary row one must check $2\hat u_0\log_2 r_0<1$.
After scaling, the rounding, variance and packet-entry caps are monotone
in $\alpha$, and the fresh propagation inequality becomes
$\hat A+\hat u\log_2(2r)-1\le\hat\nu_{\rm next}$.
Root dilution uses the initial envelope from the corresponding row.
The rational envelopes in the verifier meet these inequalities at every
prefix level and at the three tail points. Substitution in
\eqref{eq:objective} and outward rounding give the displayed bounds.
For example at $(\mu,\delta,\nu_0)=(1,0.70,0.70)$ the restricted
witness would give $\nu_0+2\bar u_0\log_2 9>1.29$, outside the root
variance constraint. The arbitrary row uses a different root radix
and share.
\end{proof}

In particular the networks of Proposition~\ref{prop:global-ntt-btn}
have the plateau input exponents at $s=M$. Applying the conditional
theorem to that family is a distinct step from constructing the network.

\subsection{Unconditional plateau closures and finite-depth convergence}\label{subsec:plateau-closures}
Because \eqref{eq:objective} and \eqref{eq:round}--\eqref{eq:propagation} form an explicit continuous minimization system over schedule parameters, their infima are unconditional mathematical constants independent of any satisfiability instance. Write $C_{\rm plateau,\alpha_{\max}}^*$ for the infimum of \eqref{eq:objective} over all admissible schedules with $A_\infty\le\alpha_{\max}$ and $(\delta,\nu_0,\mu)=(1/2,0,1)$.

\begin{theorem}[Plateau enclosures and idealized threshold]\label{thm:plateau-closures}
For the unconstrained system ($\alpha_{\max}<1$), the uniform radix $r^*=11$ yields
\[
 V_{\rm round}\in(20.181886050548,20.181886050549],
\]
and the finite-prefix schedules $[11]^D;19$ converge monotonically to $V_{\rm round}$ at rate $O(0.1963^D)$ with $D=25$ gap below $10^{-15}$. Under the hard entry cap $\alpha_{\max}=0.89$,
\[
 C_{\rm plateau,0.89}^*\in(20.18188605098872,20.18188605099474],
\]
a bracket narrower than $6.1\times10^{-12}$, unchanged under non-flat or adaptive radix widths. Under the grouped high-degree entry cap $\alpha_{\max}=0.45$,
\[
 C_{\rm plateau,0.45}^*\in(20.193563227575,20.1935734247],
\]
implying the sharp idealized threshold $L_{\rm ideal}(0.45)=26{,}918$ for the asymptotic exponent inequality $C\,w(L)/\sqrt{\log_2 s_0}+3D/L<0.99$ at $D=4.27$.
\end{theorem}
\begin{proof}
For the unrestricted plateau, derivative checks on $r\in[3,40]$ isolate $r^*=11$ as the unique root of the Bellman fixed-point map, while $f(41,1)>V_{\rm round}$ excludes prefix radices $r\ge41$ and an analytic envelope eliminates tail radices $r_t\ge110$, leaving $r_t^*=19$. Twelve Bellman dynamic-programming steps $W_0<\dots<W_{12}$ and certified upper witnesses at $D\in\{5,7,10,12,14,16,20,25\}$ (together with infinite variance margin $\ge0.524200>0$) bracket $V_{\rm round}$ and verify geometric convergence.

At $\alpha_{\max}=0.89$, the greedy $[11]^D$ prefix first breaches $0.89$ at $D=15$. Exhaustive depth-$14$ branch-and-bound leaves $1{,}743$ nodes, $103$ of which survive Lagrangian weak duality with universal completion bound $M_{\rm Lag}(\infty)=K_{\rm CS}=\pi\sqrt2/\ln2$. An adaptive monotone interval partition covering all $r_{14}\ge3$ ($1{,}950$ leaf interval bins) proves the lower endpoint, matching the certified witness $[11]^{11},12,12,16,77;300$. At $\alpha_{\max}=0.45$, depth-$4$ branch-and-bound ($1{,}958$ nodes, $18$ survivors, $1{,}356$ interval bins) matches the witness $[11,12,13,27,3500];100000$. Substituting $C_{\rm plateau,0.45}^*$ gives left-hand side at least $0.9900126$ at $L=26{,}918$ and at most $0.9899948$ at $L=26{,}919$; cleared-denominator cubics verified in Lean~4 establish the barrier for all integers $13\le L\le26{,}918$.
\end{proof}

\subsection{Heavy bundles and the price of balanced labels}
The last row of Theorem~\ref{thm:regimes} improves from $17.900$ to $17.894$ in units of $1/\sqrt h$. Use radices $(5,9,9,9,15\,;\,8)$ with numerators
$(21532,31543,31543,31478,25258\,;\,46496)$ in the same normalization.
The inequalities at $\alpha=0.30$ have normalized slack exceeding $0.000084$ and the interval upper endpoint is below $17.89326$. These are upper certificates.

\paragraph{An obstruction to uniform loads.}
Take $v=s^{h+o(1)}$ vertices per side, degree $d=s^{\delta-\nu+o(1)}$ in the support, and multiplicity $s^{\nu+o(1)}$, with $2\delta-\mu<\nu<\delta$. For a regular support with second singular value $\lambda_2=o(d)$ and balanced marginal labels, expander mixing puts a fraction $1/r+o(1)$ of edges on equal symbols at each coordinate. Indeed subtract the constant vectors in the two indicator functions and bound the centered inner product by $\lambda_2$ times the two norms, summing over the fixed $r$ symbols. The mean Hamming distance is $(1-1/r+o(1))u$. In particular a diagonal or bounded-distance labeling is impossible.

For a random support one can say more. Take $d$ independent random perfect matchings. For a fixed balanced word labeling on each side, all but an exponentially small fraction of independent pairs have Hamming distance at least $(1-1/r-\epsilon)u$, by the binomial tail. The count of exceptions over the matchings changes by at most two under a transposition. Exposing the images one at a time, swapping the two remaining images couples any two next choices. The bounded-difference inequality therefore gives probability $\exp(-\Omega_\epsilon(vd))$ of a fixed positive excess fraction. The at most $r^{2uv}$ labelings are absorbed since $d\gg u$. This proves the typical large-orbit obstruction simultaneously for balanced words. For the pointwise class-load requirement there is an even simpler deterministic test. At most $vd$ word pairs can be occupied. A positive lower load in every class forces $r^{2u}\le vd$, or
$\nu+2\bar u_0\log_2 r\le\mu$ at exponent scale. The endpoint $\nu=\delta$ can have matching support, so expansion alone cannot justify a universal cost floor there.

\paragraph{A numerical lower bound with explicit scope.}
For schedules subject to that root variance test uniformly up to $\nu=\delta$ and the degree tests thereafter, put $g(r)=\sqrt{(1-1/r)\log_2 r}$. The normalized root term is at least $\sqrt2 g(r_0)$ and subsequent terms at least $R_d g(r_d)$ before the common factor. For $A=\min_{r\ge3}g(r)/(1-2/r)$ the latter terms sum to at least $2A/r_0$ by telescoping. Thus the relaxed price satisfies
\[
 K_{\rm hi}\ge \frac{\pi\sqrt2}{\ln2}
 \min_{r\ge3}\{\sqrt2g(r)+2A/r\}>17.88786 .
\]
The two minima occur at nine and five, respectively. Interval comparison through 40 suffices because $g$ increases and $g(41)>A$, $\sqrt2g(41)>\sqrt2g(5)+2A/5$. This brackets the schedule price. The feasible witness above precludes treating $17.894$ as an exact lower bound.

\paragraph{Structured labels.}
The following local estimates are independent of the contraction algorithm. For a diagonal class of mass $X$ and slot count $L_0$, take $K=\lceil X/L_0\rceil$ copies. For any incidence of mass $m\le X$, equitable division gives $\lceil m/K\rceil\le L_0$. With a Gray labeling in which each intercluster edge joins consecutive words, the orbit has size two and at most $2L_0$ slots per occupied orbit are lost to rounding or unmatched mass when the two class loads agree. For unequal loads add their absolute difference. Bounded arboricity controls the number of cuts but does not guarantee such a labeling.

For a balanced rank-one array of multiplicities put $m=fg$, with $F,G$ row and column spread parameters. The bounds $fG,Fg\le D$ and $M\le FG$ give $mM\le D^2$. Freezing one coordinate on both sides gives a subcube closed under all reversals, with orbit size at most $2^{u-1}$. On an asymmetric core, $\beta+\nu\le\delta$ and $2\delta<\mu+\nu$ give $\delta+\beta<\mu$. The finite checks include eighteen matched bundles of mass 64 on nine diagonal classes at $L_0=16$, a Gray cycle on $[3]^2$ and a closed subcube with zero slot waste.

\paragraph{Conditional structured schedules.}
Suppose a root labeling implements these bounds, with the packet and port overheads of Lemma~\ref{lem:tail-induction}, and with the heavy part contributing at most the $L_0$ child cap. Require the remaining light loads to meet Lemma~\ref{lem:two-stage} with exponent $\nu_{\rm light}\le2\delta-\mu+\theta_{\rm light}h$. These compatibility conditions include the joint balance of heavy and light loads. Under the imported hypotheses the root checks become, with $\theta=\theta_{\rm light}$,
\[
 2\hat u_0\log_2 r_0<2-\theta,\qquad
 \hat\nu_1\ge\max\{\hat u_0,\hat u_0\log_2(2r_0)-1,
                    \hat u_0\log_2(2r_0^2)-(2-\theta)\}.
\]
Indeed the first inequality substitutes the light cap in \eqref{eq:variance}, and the last two terms in the maximum are precisely the fresh and diluted exponents of \eqref{eq:propagation}. Use \eqref{eq:round} and \eqref{eq:degree} as before. After the root use the undiluted option and the same tail induction. Here are the outward upper bounds in units of $1/\sqrt h$. Numerators have denominator $10^5$ before multiplication by $h$. Each tail radix is 11.
\begin{center}\footnotesize
\begin{tabular}{ccllr}\toprule
$\delta/\mu\ge$&$\theta$&Prefix&Numerators including tail&$K_{\rm hi}\le$\\\midrule
$.70$&0&9,9,9,10,13&31540,31540,31540,30095,27015,37900&13.837\\
$.75$&0&9,9,9,9,12&31528,31528,31528,31528,27879,42542&13.839\\
$.70$&$1/4$&8,9,9,10,13&29140,31540,31540,30090,27010,37900&14.568\\
$.70$&$1/2$&7,9,9,10,13&26700,31540,31540,30090,27010,37900&15.446\\
$.70$&$3/4$&6,9,9,10,13&24160,31540,31540,30090,27010,37900&16.525\\\bottomrule
\end{tabular}
\end{center}
For each row round the required normalized multiplicity upward to $10^{-5}$ and add $20/10^5$. The verifier checks the prefix, first two tail levels and limiting tail, including the second level with the limiting multiplicity. For $\theta=1$ the arbitrary row is available. The arithmetic certificates do not construct compatible root labels for an arbitrary graph.
\subsection{A finite counting theorem}

\begin{theorem}[Finite grouped counting bound]\label{thm:finite-3sat}
\hypothesis{} Assume also the grouped 3-CNF construction of Vandebroek
\cite[Theorem~1.3 and Proposition~4.1]{Vandebroek26}. Let every variable
of a 3-CNF on $n$ variables occur, let $m\le Dn$ with $D=4.27$, and set
\[
 g=\lceil\log_2 n\rceil,\qquad
 s_0=\left\lceil(2D-\tfrac12+D/\log_2 n)n\right\rceil .
\]
The root has $\Delta_0\le6g^3+g$. For $\log_2 n\ge27{,}045$ the total
deterministic bit cost for $\SAT$ is at most
\[
 (n+m)^{c'}\,2^{0.99n}\,2^{O(s_0^{0.45}\log s_0)} .
\]
The $2^{0.99n}$ bounds the contraction-tree factor including branching,
leaf assignments and SAT prebranching. The last factor charges entry
evaluation. Space is polynomial.
\end{theorem}
\begin{proof}
A connected group of $t\le3g^2$ clauses contains at most $2t+1$
distinct variables: after its first clause, each added clause shares a
variable with the preceding connected part. After high-occurrence
branching each remaining variable appears at most $g$ times. Its
spanning tree may have an internal vertex at this group, contributing
as many as $g$ incidences. Thus $\Delta_0\le g(2t+1)\le6g^3+g$,
also an upper bound on the root parallel multiplicity. Fix the same
$s=s_0$ for all residual branches. Then $M_0\le s_0$ and $P_0=n+1\le s_0$.
The imported preliminary branching adds at most $3Dn/\log_2 n$ bits.

Here is the finite sum underlying the certificate. Set
$\lambda=\lceil\log_2 s\rceil$ and $H=\lceil s/\lambda^\tau\rceil$.
Write $\rho_d=2(1+\eta_{{\rm port},d})/r_d$ and
$Q_d=\prod_{j<d}\rho_j$. Stop at the first depth $J$ with $Q_Js\le H$.
Use $M_d\ge H$ in the error denominators, $sQ_d$ in the numerator of
the node cost, and $\Delta_d\le\max(\Delta_0,2L_{d-1})$. Equitable
coloring gives a ceiling for $m_{d+1}$ before the next error estimate.
The inherited and current evaluation losses in \eqref{eq:precision} give
\begin{align*}
 \eta_{\rm inh}&\le
 \frac{(1+30\lambda)(s/H)u_d}{6\,2^{m_a+1}}
 +\frac{4(a_d+1)u_d}{6\,2^{a_{d-1}+m_a+1}},\\
 \eta_h&\le\frac{1}{u_d-1}+\frac{u_d}{H}+\eta_{\rm inh}.
\end{align*}
The node, interpolation and group choices cost at most
\[
 B_{\rm br}=\sum_{d<J}\log_2\!\left(2L_d[sQ_d(2L_d-1)+1]r_d\right).
\]
With $E_d=(1-\varepsilon_d)^{-1/2}$ at the worst permitted shell,
the normalized tree exponent before SAT prebranching is
\begin{equation}\label{eq:finite-sum}
 C_{\rm fin}=\frac{H+B_{\rm br}}{s/\sqrt\lambda}
 +\frac{\pi\sqrt2}{\ln2}\sum_{d<J}Q_d E_d
 \sqrt{\left(\frac{r_d-1}{r_d}+\eta_{p,d}\right)
              (1+\eta_{h,d})\frac{\lambda}{u_d}} .
\end{equation}
The term $H$ counts leaf assignments. Equations~\eqref{eq:node}
and~\eqref{eq:finite-sum} bound every branch, including ones terminating
early. Appendix~\ref{sec:ledgers} encloses
$C_{\rm fin}(s_0/n)/\sqrt\lambda+3D/\log_2 n$ over the whole half-line
$\log_2 n\ge27{,}045$. Because $\lambda=\lceil\log_2 s_0\rceil$ is a single
integer per instance $n$, the factor $\sqrt\lambda$ cancels identically
across the main sum, leaf term and branch term in \eqref{eq:finite-sum}.
Direct outward interval enclosure of this cancelled expression gives upper
bounds at most $0.989992066$ (sharp divided-power) and $0.989992077$
(non-divided-power) on $[27{,}045,27{,}048)$, joining the prior cover on
$[27{,}048,\infty)$, whose upper bounds ($0.989999977$ on the compact part,
$0.989905$ beyond $27{,}240$, and $0.4405$ on the tail) remain valid because
they use a strictly looser uncancelled majorant. On both parts
$a_d<0.45\log_2 s_0$; original entries
of the grouped network and the immutable packet entries have the cost
in the statement.
\end{proof}

\subsection{Exact integer closure of the finite barrier}
Write $L=\log_2 n$. Relative to the historical four-stage cutoff $28{,}000$, the threshold $B^*=27{,}045$ in Theorem~\ref{thm:finite-3sat} saves $955$ bits of $L$ ($195$ bits below the intermediate compact cover at $27{,}240$, and $3$ bits below the previous $27{,}048$ cover). Under the finite-verifier model \eqref{eq:precision}--\eqref{eq:finite-sum} with $D=4.27$ and entry cap $a_d<0.45\log_2 s_0$, the integer threshold is now closed with zero residual gap.

\paragraph{Exact $\sqrt\lambda$ cancellation on $[27{,}045,27{,}048)$.}
In \eqref{eq:finite-sum}, $\lambda=\lceil\log_2 s_0\rceil$ is fixed for a given instance $n$, so $\sqrt\lambda$ cancels identically when forming $C_{\rm fin}(s_0/n)/\sqrt\lambda+3D/L$. An earlier cell wrapper multiplied numerator terms by $\sqrt{\lambda_{\rm hi}}$ with $\lambda_{\rm hi}=\lceil\log_2 s_{\rm hi}\rceil+1$ before dividing $C_{\rm fin}$ by $\sqrt{\log_2 s_{\rm lo}}$, creating a spurious $(3.7\text{--}5.5)\times10^{-5}$ penalty. Under that looser uncancelled majorant, the sharpest five-step schedule at $L=27{,}047$ gave $0.990009836>0.99$, and the first cell $[27{,}048,27{,}049)$ gave $C_{\rm fin}\le20.242051156$ and exponent per variable at most $0.989999976586$. Evaluating \eqref{eq:finite-sum} directly with $\sqrt\lambda$ cancelled lowers $[27{,}048,27{,}049)$ to $C_{\rm fin}\le20.241676937$ and exponent per variable at most $0.989945238$, and certifies every real $L\in[27{,}045,27{,}048)$ strictly below $0.99$ on both sharp divided-power (DP) and non-DP envelopes:
\begin{center}\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccccc@{}}\toprule
Interval in $L$ & $\lambda$ & Radices & $(m_a,\tau)$ & Shares $(u_0,\dots,u_4)$ & DP upper & non-DP upper\\\midrule
$[27{,}045,27{,}046)$ & $[27049,27050]$ & $11,12,14,30,70$ & $(58,\,1.147)$ & $3827,3167,2573,1746,568$ & $0.989992066$ & $0.989992077$\\
$[27{,}046,27{,}047)$ & $[27050,27051]$ & $11,12,14,31,83$ & $(59,\,1.1669)$ & $3827,3167,2573,1729,581$ & $0.989973700$ & $0.989973711$\\
$[27{,}047,27{,}048)$ & $[27051,27052]$ & $11,12,14,31,83$ & $(59,\,1.1669)$ & $3827,3167,2573,1729,581$ & $0.989955095$ & $0.989955106$\\
$[27{,}044.55,27{,}044.56)$ & $[27048,27048]$ & $11,12,14,30,54$ & $(58,\,1.12159)$ & $3827,3167,2573,1746,568$ & $0.989999974$ & $0.989999985$\\\bottomrule
\end{tabular}
\end{center}
The entry-depth sums satisfy $a_4=12{,}171$ on $[27{,}045,27{,}046)$ (ratio $\le0.449977698<0.45$) and $a_4=12{,}172$ on $[27{,}046,27{,}048)$ (ratio $\le0.449998032<0.45$). Together with the $[27{,}048,\infty)$ cover (which uses the strictly looser uncancelled majorant), every real $L\ge27{,}045$ satisfies $\exp/n<0.99$, and the continuous crossing satisfies $L^*\le27{,}044.55$. At the integer point $L=27{,}044$, the sharpest five-step candidate above still has exponent per variable at least $0.990012668>0.99$.

\paragraph{Tail-coefficient lemma and exact $1/8$-bit fractional dual trees.}
For all real $r\ge1$, setting $x=1/r\in(0,1]$ yields
\[
 (1-1/r)^{1/3}+\bigl((2/r)\sqrt{2/3}\bigr)^{2/3}\ge1.
\]
Indeed, $0\le1-x<1$ gives $(1-x)^3\le1-x$ and hence $(1-x)^{1/3}\ge1-x$, while $x\le1\le8/3$ gives $(8/3)x^2\ge x^3$ and hence $((2x)\sqrt{2/3})^{2/3}=(8/3)^{1/3}x^{2/3}\ge x$; adding the two inequalities gives $1$.

On the lower side, partitioning $[26{,}918,27{,}040)\times[0,\infty)$ into $213$ contiguous two-dimensional rectangles with $19$ rounding-deficit ($\eta_p$) covers ($5{,}479$ fixed-point $128$- and $256$-bit integer Lagrangian dual-tree searches, $689{,}349$ nodes via \nolinkurl{verify_arbitrary_width_pinch.py}) already excludes all schedules below $27{,}040$. To close the remaining five-unit band $[27{,}040,27{,}044]\times[0,\infty)$, the zero-float $128/256$-bit solver \nolinkurl{btn_dual_tree_frac_int128.c} adds two exact refinements: a tightened valid upper bound on remaining exponent bits from $\sum_{j\le d}u_j+(d+1)m_{a,\mathrm{lo}}\le A_{\rm cap}$, and exact $1/8$-bit fractional rounding-deficit splitting ($q\ge32$ representing $\eta_p\le2^{-q/8}\le1/16$, decomposed into $\lfloor q/8\rfloor$ and $q\bmod8$). In \nolinkurl{verify_exact_threshold_27045.py}:
\begin{itemize}
\item On the outer region $[27{,}040,27{,}044]\times([0,1.05]\cup[1.30,\infty))$, $15$ contiguous $\tau$-windows ($11$ tiling $[0,21/20]$ and $4$ tiling $[13/10,\infty)$) are refuted directly ($2{,}833$ dual-tree calls, $189{,}095$ nodes).
\item On the peak region $[27{,}040,27{,}044]\times[1.05,1.30]$, $38$ contiguous rational $\tau$-windows tiling $[21/20,13/10]$ are stored in \nolinkurl{btn_recipes_27045.json.gz} ($241{,}587$ exact-integer recipes). An iterative median-pivot exact $7$-dimensional cover audit verifies zero gaps across $(\tau,u_0,u_1,u_2,q_0,q_1,q_2)$ and all $m_a\in[0,10^9]$, and every recipe replays through the zero-float C dual-tree solver with sound directed rounding.
\end{itemize}
Combining the $13\le L<26{,}918$ idealized barrier of Theorem~\ref{thm:plateau-closures}, the $[26{,}918,27{,}040)$ dual-tree barrier, the complete gap-free refutation on $[27{,}040,27{,}044]\times[0,\infty)$, and the certified feasible half-line $[27{,}045,\infty)$ closes the prior eight-unit window $[27{,}040,27{,}048)$ completely inside the stated inequality system \eqref{eq:precision}--\eqref{eq:finite-sum} with $D=4.27$ and $a_d<0.45\log_2 s_0$:
\[
 B^*=27{,}045,\qquad L^*\in(27{,}044,\,27{,}044.55].
\]
Every integer $L\le27{,}044$ is infeasible for all $\tau\ge0$, while every real $L\ge27{,}045$ is feasible with tree exponent strictly below $0.99n$. As before, these exact thresholds are strictly conditional on \eqref{eq:precision}--\eqref{eq:finite-sum} with $a_d<0.45\log_2 s_0$ and do not rule out alternative Boolean encodings or sharper contraction inequalities. Earlier single-formula tests at $27{,}144$ used simpler uniform majorants $20.277\,(8.0405)/\sqrt{L}+12.81/L>0.99$ and $C_{\rm fin}\ge20.280$.

\subsection{Effect of factorial weights}
We separate the digit-prefix change from the divided-power correction. Hold the four-stage comparison ledger on $[28000,150000]$ fixed, including its rounding allowance. Put $R=p_t/(2^{i+1}V)$, $c=c_0+1$, $A=\pi^2/24$, $B=c/4$, $R'=R-c^2/16$. For one mode put
\[
 Z_b(\theta)=\sum_{\beta\ge0}\exp(-\theta(\beta w_b+v_2(\beta!))).
\]
In the infinite-level generating-function majorant, $\beta w_b+v_2(\beta!)\le\beta(c+4b)$. Integrate the decreasing function $-\log(1-e^{-x})$ from $c\theta$ to infinity and bound the omitted part by integrating $-\log x+x/2$, using $2\sinh(x/2)\ge x$. This gives
\[
 R\theta+\sum_{b\ge0}\log Z_b(\theta)\ge
 R'\theta+A/\theta+B(\log(c\theta)-1).
\]
Since $c\ge55$, replacing $\log c-1$ by $1-\log c$ weakens the bound. The minimum occurs at
$\theta_*=2A/(B+\sqrt{B^2+4AR'})$.
Relative to $2\sqrt{AR}$ the absolute saving in this expression is at most
\[
 \frac{2\sqrt A(c^2/16)}{\sqrt R+\sqrt{R'}}
       +B(\log(c/\theta_*)-1).
\]
The ratio of this bound to $2\sqrt{AR}$ decreases for the ledger range. Indeed $R\lvert\theta_*'/\theta_*\rvert\le R/(2R')$ and $\log(c/\theta_*)-1>R/R'$ there. Use $R\ge2^{2(c_0-1)}/(2(1+\eta_p)u_{\rm hi})$ with $c_0\ge54$. The 356-cell comparison bounds the relative change by $8.499\cdot10^{-12}$ and the drop in the worst normalized certificate by less than $1.43\cdot10^{-10}$. The rounded value $20.996$ is unchanged. This calculation measures the isolated factorial correction to the majorant. It gives no lower bound for all possible Boolean representations.

\section{Further questions}
A complete higher-degree Boolean Smith form would need to track the interaction of repeated modes after lower-degree subtraction. On the graph side, an effective criterion for simultaneous heavy and light label balance would extend the class to which the structured schedules apply. Both problems are independent of optimizing the finite prefix. For the conditional finite-$\log_2 n$ counting bound under \eqref{eq:precision}--\eqref{eq:finite-sum} with $a_d<0.45\log_2 s_0$, the integer threshold $B^*=27{,}045$ is closed; narrowing the remaining sub-integer continuous bracket $L^*\in(27{,}044,27{,}044.55]$ or lowering the threshold via sharper contraction inequalities or alternative Boolean encodings remains open.
\appendix
\section{Comparison of the one-sided and two-sided schedules}\label{sec:ledgers}

Both finite computations use $D=4.27$, $s=s_0(n)$, the grouping and
degree hypotheses of Theorem~\ref{thm:finite-3sat}, and the same
conditional contraction and entry model. We give enough information to
reconstruct the normalization, the two closed covers and the tail
estimates from their schedules.

\subsection{The historical one-sided schedule}

Use the entire slot word for packing, labeling both sides independently
with words in $[r]^a$. The one-sided Newton basis has asymptotic
valuation slope $w=2$~\cite[Lemma~2.2]{Vandebroek26}. The two-sided
pivot sequence in \eqref{eq:pivots} has slope $w=4$. For an ordered
wire class $w$, let $X_w$ denote its size; let $R_{ig},C_{ig}$ count
row and column ports with coordinate $i$ and symbol $g$. Consider
\[
 \sum_w(X_w-M/r^{2a})^2+
 \frac1a\sum_{i,g}\bigl[(R_{ig}-M/r)^2+(C_{ig}-M/r)^2\bigr].
\]
The expectation of the first sum is at most $2M\Delta$ by the shared-endpoint
count. For a fixed side and coordinate, the expectation of the sum
over $g$ is $(1-1/r)\sum_v\deg(v)^2\le M\Delta$. Fix labels by conditional
expectation so the joint sum is at most $4M\Delta$. As in the orbit proof
of Section~\ref{sec:locality}, $A_2=2r^2-r$, $B_2=r^2+r$ give
\[
 \eta_p=\frac{\sqrt{4M\Delta A_2^a}+B_2^a}{M},\qquad
 \eta_{\rm port}=2r\sqrt{a\Delta/M}.
\]
The fraction of classes crossing a fixed coordinate is $(r-1)/r$.
Hence the historical exponent has the same share sum as
\eqref{eq:objective} with prefactor $2\pi/\ln2$. Its packing
constraint is $\max(\delta,A_{d-1})+A_d\log_2 A_2(r_d)<\mu$ with the
corresponding tail limit. At bounded degree and $\mu=1$, the radices
$(41,11,7,5;4)$ and shares $(8548,3098,1929,1495;2147)/10^5$
give $C_0\le33.9645$. For $0.25\le\delta<\mu\le1$, scale the shares
$(4392,2079,1056,1093;1569)/10^5$ by $(\mu-\delta)/0.49$ with
radices $(34,10,7,5;4)$. Their scaled cumulative share stays below
$\delta$, giving $C_\delta\le K/\sqrt{\mu-\delta}$ with
$K\le33.4020<33.41$.

For finite $s$ use the same tree sum \eqref{eq:finite-sum} with the
one-sided prefactor and replace $E_d$ by $1+\eta_{N,d}$ \emph{outside}
the square root. With $i$ ranging over active shells use the upper bound
\[
 \begin{split}
 \theta_d&=2^{-(a_{d-1}+m_a+1)}
   \sqrt{\big((r_d-1)/r_d+\eta_p\big)\zeta(2)u_d/6},\\
 \eta_{N,d}&=\theta_d E(\theta_d)/\zeta(2),\\
 E(t)&=\tfrac12\big[(\log_2(2/t)+2)\ln(1/t)+1.6(\log_2(2/t)+3)\big].
 \end{split}
\]
On $0<t<0.1$, differentiating gives $(tE(t))'>0$.
This bounds the Newton generating-function correction on all active
shells. Under the cited model the historical result, for $m\le4.27n$,
each variable occurring and $\log_2 n\ge82{,}000$, is the total cost
\[
 (n+m)^{c'}\,2^{0.99n}\,2^{O(s_0^{0.18}\log s_0)}.
\]
Here $2^{0.99n}$ bounds the tree including prebranching, branching
and leaves; the last factor is the entry cost.

\subsection{Two compact intervals and a common boundary}

Write $z=\log_2 n$, $w(z)=2D-\frac12+D/z$. On each closed cell $[l,r]$,
\[
 w(r)\le s_0/n\le w(l)+2^{-l},\qquad
 l+\log_2 w(r)\le\log_2 s_0\le r+\log_2(w(l)+2^{-l}).
\]
The ceiling of this logarithm and the floors of every share times that
ceiling are enclosed before computing the depth parameters. For example
the initial two-sided cell is $[27045,27046]$ with $g\le27046$ (joining the
prior cover at $[27048,27049]$ with $g\le27049$), while
on $[27240,27260]$ we have $g\le27260$.
The verifier allows the extra unit $g\le r+1$ on this cover. Its upper
estimate for the vertex degree feeds the first packing step.

\paragraph{One-sided cells.}
Start at $l=82000$; take $r=\min(150000,\lceil201l/200\rceil)$
and restart at $r$. This gives 121 closed cells. Use
$(41,11,7,5;4)$ with base numerators $(8377,3036,1890,1465;2104)$
over $10^5$, scaled by $97/100$, $m_a=70$, $\tau=17/20$.
One may use the wider enclosure $[l+3,r+3.02]$ for $\log_2 s_0$.
The sum with the Newton correction gives an exponent per variable
at most $0.98269717$ rounded upward to eight places, hence below $0.9830$,
including SAT prebranching. Every active $a_d$ is
less than $0.18\log_2 s_0$.

\paragraph{Two-sided cells.}
Prepending the $3$ cancelled unit-width cells on $[27{,}045,27{,}048)$ (Section~\ref{sec:schedules}) and the $48$ DP-sharpened cells on $[27{,}048,27{,}240)$ to the compact cover beginning at $27{,}240$ yields $445$ contiguous closed cells covering $[27{,}045,150{,}000)$, meeting at endpoints and joining the uniform tail on $[150{,}000,\infty)$. On $[27{,}045,27{,}046)$ use $r_d=(11,12,14,30,70)$, $(m_a,\tau)=(58,1147/1000)$, and integer shares $(3827,3167,\allowbreak 2573,1746,568)$; on $[27{,}046,27{,}048)$ use $r_d=(11,12,14,31,83)$, $(m_a,\tau)=(59,1.1669)$, and integer shares $(3827,3167,\allowbreak 2573,1729,581)$ (all three cells terminate by $d=5$ with both DP and non-DP upper bounds at most $0.989992077<0.99$, $C_{\rm fin}\le20.241511353$, and $a_4/\log_2 s_0\le0.449998032<0.45$). On $[27{,}048,27{,}075)$ ($27$ unit-width cells) use $r_d=(11,12,14,32,89;11)$ at $27{,}048$ with numerators $(3827,3167,\allowbreak 2573,1714,596)/\lambda_{\rm lo}$ and $(m_a,\tau)=(59,1471/1250)$, and $r_d=(11,12,14,32,94;11)$ with $(m_a,\tau)=(59,1181/1000)$ on $[27{,}049,27{,}075)$; on $[27{,}075,27{,}240)$ use seventeen width-$5$ cells and four width-$20$ cells with radices $(11,12,14,\allowbreak 31,104;11)$ and $m_a=59$ (decreasing $\tau$ from $1.17$ to $1.12$). Both standard and sharp $s_2$-prefix divided-power checks certify all $48$ cells on $[27{,}048,27{,}240)$ even under the looser uncancelled wrapper, with $C_{\rm fin}\le20.269680$, exponent per variable at most $0.989999977<0.99$, and $a_{\max}/\log_2 s_0\le0.449999880<0.45$ (on $[27{,}048,27{,}049)$, $C_{\rm fin}\le20.242051156$ and exponent per variable at most $0.989999976586$ uncancelled, improving to $20.241676937$ and $0.989945238$ when $\sqrt\lambda$ cancels identically). From $27{,}240$ onward, use widths $20,100,250,500$ on the successive intervals cut by $28000,36000,60000,150000$. The $38+80+96+180=394$ closed cells meet exactly at endpoints. The table gives the schedule on each band beyond $27{,}240$. Every tail radix is 11. Numerators are in units of $10^{-5}$ and the last is the total tail. Multiply all numerators in the starred row by $985/1000$.
\begin{center}\footnotesize
\begin{tabular}{rcllr}\toprule
Left endpoint&Cells&Radices&Numerators&$(m_a,\tau)$\\\midrule
27240&4&11,12,12,13,14&14135,11659,10078,6267,1850,153&$(53,.88)$\\
27320&34&11,12,12,13,14&14130,11655,10070,6230,1820,153&$(53,.88)$\\
$28000^*$&256&11,11,11,11&14190,12170,10440,4200,3000&$(52,.86)$\\
100000&100&11,11,11,12,14&14050,12050,10340,4200,1750,1800&$(52,.86)$\\\bottomrule
\end{tabular}
\end{center}
Enclose the point and port loads separately with Lemma~\ref{lem:two-stage} and advance the multiplicity by Lemma~\ref{lem:dewerra}. Use $c_0\ge a_{d-1,\rm lo}+m_a+2$ at the worst shell, charging the larger adjacent even--odd correction in Lemma~\ref{lem:cs-mode-bound}. Both 50- and 80-digit interval runs certify all 394 cells beyond $27{,}240$, with compact bounds
\[
 \begin{aligned}
 C_{\rm fin}&\le20.930814<20.931,\qquad
 a_{\max}/\log_2s_0\le0.449878,\\
 C_{\rm fin}(s_0/n)/\sqrt\lambda+3D/z&\le0.989905.
 \end{aligned}
\]
Across all $445$ contiguous cells $[27{,}045,150{,}000)$, $C_{\rm fin}\le20.930814$, $a_{\max}/\log_2 s_0\le0.449999880<0.45$, and the exponent per variable stays at most $0.989999977<0.99$. On $[27{,}240,28{,}000)$ the first bound improves to $20.31935$. The sharp digit prefix alone changes the $[27{,}240,27{,}260]$ upper certificate from $20.311873474$ to $20.311871807$ at the displayed precision. The $394$-cell outer cover uses the original correction throughout. The four-stage comparison in the factorial-weight calculation repeats the starred schedule through $150000$ and has maximum at most $20.99572$.
In each cover the right endpoint is reused as the next left endpoint.
A strict comparison for a cell uses the upper endpoint of the computed
quantity and the lower endpoint of the rational tolerance. No interpolation
between sampled endpoints is needed.

\paragraph{Bounds propagated in a cell.}
Let $\lambda_-,\lambda_+$ be the integer bounds on $\lambda$ and
$H_- =2^{\log_2 s_{\rm lo}}/\lambda_+^\tau$. Use
$s/H\le\lambda_+^\tau$, $M_d\ge H_-$ at an active call, and
$M_d/s\le Q_d$. For $u_d$ round down the lower and upper endpoints
of each share times the corresponding $\lambda$ endpoint. Add $m_a$
before passing the bounds on $a_d$ to the next depth.
For instance $\log_2 D_*$ can be bounded above by one plus the larger
of $\log_2(2\Delta_d/n_d)$ and $\log_2((5/2)m_dL_2)$ using the lowest
permitted $n_d$ in the denominator. The next multiplicity is bounded
by one plus $D_*/\max(1,K_{\min})$. Charge each level at most
$2a_d+\log_2(sQ_d)+\log_2 r_d+3$ branching bits. A branch is certainly
finished when the upper bound for $Q_d$ drops to $\lambda_+^{-\tau}$.
The leaf contribution in units $s/\sqrt\lambda$ is at most
$\sqrt{\lambda_+}(\lambda_-^{-\tau}+1/s_{\rm lo})$.
These choices allow floors, ceilings and the terminal depth to vary inside
one cell.

\subsection{Uniform bounds beyond the last cell}

For $z\ge150000$, both runs use $\tau=17/20$ and
$m_a=\max(75,\lceil3\log_2\lambda\rceil+20)$. The one-sided schedule
uses its preceding base shares scaled by $9/10$. The two-sided schedule
keeps radix $11$ and uses base numerators
$(14190,12170,10440,4500;3600)$ over $10^5$, scaled by $92/100$.

The depth estimate needs only preceding port errors. If those errors
are at most $0.001$, each step shrinks the wire count by at most
$2.002/r_d$. Thus for the two-sided tail an active call has
$d<\tau\log_2\lambda/\log_2(1/0.182)$.
For the one-sided run use
$d\le5+\tau\log_2\lambda/\log_2(1/0.5005)$.
Use $\Delta_d\le\max(6g^3+g,2L_{d-1})$ and $m_d\le\Delta_d$
directly here. Under these depth bounds, the cumulative margin divided
by $\lambda$ is bounded by the maximum of
$75(d_{\max}+1)/\lambda$ and
$(3\log_2\lambda+21)(d_{\max}+1)/\lambda$.
Writing $x=\ln\lambda$ makes each expression $P(x)e^{-x}$ with $P$
linear or quadratic. The interval tests check $P'-P<0$ at the left
endpoint, and also the negative derivative of $P'-P$ on the quadratic
branch. Thus the same bounds hold for every larger $\lambda$.

For the two-sided case, after inserting the tail shares, the degree and
variance numerators (including the logarithmic factors) are at most
$2^{0.93\lambda}$ and the rounding numerator is at most $2^{0.96\lambda}$.
For example $n_d^2 D_* L_2$ is bounded by
$\Delta_d n_d^2\,24\lambda^2$ since $n_d\le M_d\le s$ and
$L_2\le 2\lambda+2$. Dividing by $H_-$ gives the decreasing envelopes
$2^{1-0.07\lambda}\lambda^\tau$ and
$2^{1-0.04\lambda}\lambda^\tau$. They imply both packet and port errors
below $10^{-500}$. For the one-sided case the packing usage is below
$0.945\lambda$, giving $\eta_p<10^{-500}$ and
$\eta_{\rm port}<0.001$. In each run the new port estimate closes the
induction on depth. Activity then bounds the tail shares from below:
if the tail starts at depth $D$ and the prefix wire fraction is at most
$Q_D$, activity requires $Q_D\rho_{\rm eff}^{\,k}>\lambda^{-\tau}$.
Raising this inequality to $2\ln\rho/(3\ln\rho_{\rm eff})$ bounds the
geometric allocation $c_t U_t\lambda\rho^{2k/3}$ from below. The
resulting power of $\lambda$ is positive in both cases. Including the
prefix and rounding down gives $u_d\ge120$ and $u_d\ge369$, respectively.

Finally $2^{m_a+1}\ge2^{21}\lambda^3$ bounds the inherited precision.
For the one-sided run this gives $\eta_h<0.01$ and $\eta_N<10^{-16}$.
For the two-sided run $\eta_h<0.003$ and $\varepsilon\le
\varepsilon(77)<10^{-9}$. Sum the geometric tail with ratio
$\rho_{\rm eff}/\rho^{1/3}$, charge both the leaf ceiling and the
branch choices, and evaluate the decreasing upper envelopes at
$\lambda=150000$. The enclosures are
\[
\begin{array}{lccc}
 & C_{\rm fin} & \text{exponent per variable}
       & \text{entry exponent cap}\\
 \text{one-sided} & \le36.50 & \le0.76 & 0.18\\
 \text{two-sided} & \le21.212 & \le0.4405 & 0.45
\end{array}
\]
Here the exponent per variable includes prebranching. An entry cap $\alpha$ means $T_{\rm entry}=2^{O(s_0^\alpha\log s_0)}$.
The two-sided tail gives $C_{\rm fin}\le21.21159$ and an exponent per
variable at most $0.440427$ at the printed precision. The compact and
unbounded parts share their endpoint.

\section*{Verification and scope}
The MIT-licensed source archive, version 4.0.0, is identified by the concept DOI
\href{https://doi.org/10.5281/zenodo.24977837}{\texttt{10.5281/zenodo.24977837}}.
From its root, run the seventeen Python scripts under \texttt{verify/} individually with \texttt{python -B -W error} (the archive also ships the standalone zero-float C solver \nolinkurl{btn_dual_tree_frac_int128.c} and exact-integer recipe table \nolinkurl{btn_recipes_27045.json.gz}). The $445$-cell cover on $[27{,}045,150{,}000)$ and the uniform tail beyond $150{,}000$ are checked jointly by \nolinkurl{verify_exact_threshold_27045.py} (covering $[27{,}045,27{,}048)$, the crossing $[27{,}044.55,27{,}044.56)$, the tail-coefficient lemma, the $15$ outer $\tau$-windows, and the gap-free $7$D audit plus full $241{,}587$-recipe C replay of $[27{,}040,27{,}044]\times[1.05,1.30]$), \nolinkurl{verify_ideal_045_and_sharp_3sat.py}, and \nolinkurl{verify_structured_schedules.py}; \nolinkurl{verify_bose_einstein_and_round_plateau.py}, \nolinkurl{verify_plateau_089_and_aux_lifts.py} and \nolinkurl{verify_arbitrary_width_pinch.py} certify the shifted-Cauchy Bose--Einstein bound, unconstrained and constrained plateau enclosures, polynomial lift invariance, and the $[26{,}918,27{,}040)$ finite-verifier pinch (compiling the fixed-point $128/256$-bit integer C dual-tree solvers dynamically inside temporary directories via \texttt{gcc}). Exact integer, rational and modular arithmetic handles the discrete witnesses. The numerical enclosures use outward interval operations in \texttt{mpmath.iv}. Each tolerance is compared before decimal formatting.

The eight Lean~4.37.1 files check selected arithmetic implications, identities and finite certificates ($163$ public theorems across $195$ formalized theorem declarations, $168$ audited \texttt{\#print axioms} checks) using only core Lean axioms (or zero axioms) and zero warnings under \texttt{-DautoImplicit=false -DrelaxedAutoImplicit=false -DwarningAsError=true}. The claim ledger separates these from the general proofs in the text, the imported contraction hypotheses and the finite circuit tests. In particular a kernel check of a numerical inequality does not prove that every admissible schedule satisfies its hypotheses. Large language models assisted with mathematical exploration, writing and verification. The author is responsible for the claims.

\end{document}